\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Unconditional arithmetic quantum unique ergodicity for arbitrary fixed congruence subgroups of Sp4(Z) and fixed irreducible U(2)-types},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{locallemma}{Local multiplication lemma}
\newtheorem*{branchlemma}{Branch norm lemma}
\newtheorem*{tailprop}{Proposition (Uniform cusp bounds)}
\newtheorem*{compatlemma}{Lemma (Compatibility on the common part)}
\newtheorem*{wallprop}{Proposition (Rigidity for one wall flow)}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Kl}{\mathrm{Kl}}
\newcommand{\Si}{\mathrm{S}}
\newcommand{\frp}{\mathfrak{p}}
\newcommand{\frg}{\mathfrak{g}}
\newcommand{\frk}{\mathfrak{k}}
\newcommand{\frh}{\mathfrak{h}}
\newcommand{\frs}{\mathfrak{s}}
\newcommand{\frc}{\mathfrak{c}}
\newcommand{\frm}{\mathfrak{m}}
\newcommand{\frl}{\mathfrak{l}}
\newcommand{\sli}{\mathfrak{sl}}
\newcommand{\spi}{\mathfrak{sp}}
\newcommand{\soi}{\mathfrak{so}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\tp}{\mathsf{T}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\secnum}[1]{\S\ref{#1}}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\GSp}{GSp}

\title{Unconditional arithmetic quantum unique ergodicity\\
for arbitrary fixed congruence subgroups of $\mathrm{Sp}_4(\mathbb{Z})$\\
and fixed irreducible $\mathrm{U}(2)$-types}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove arithmetic quantum unique ergodicity for every fixed congruence
subgroup of $\mathrm{Sp}_4(\mathbb{Z})$ and every fixed irreducible
$\mathrm{U}(2)$-type. We consider normalized cuspidal joint eigenvectors
of the quadratic and quartic central operators as the quadratic energy
tends to infinity. The only Hecke equations required are those for
the symplectic operators $Z$ and $W_2$ at each prime outside a fixed
finite set. The theorem applies to old vectors and to CAP and endoscopic
forms satisfying these hypotheses, without a Ramanujan bound. Types
occurring in holomorphic representations are allowed. We make no
existence claim for high-energy sequences of holomorphic lowest-weight
vectors at fixed weight.

There is no escape of mass. The spatial matrix measures converge to
Haar probability times the normalized identity. After averaging over
the stabilizer of the limiting momentum, the ordered frame trace
converges to Haar probability even on the Klingen and Siegel walls.
The Hecke equations give an eigenvalue for $T^2$ without requiring
one for the multiplier-$p$ operator $T$. We derive a recurrence common
to both signs, construct an even amplifier for returns of flags and
test the $T^2$ equation two denominator levels from a rational splitting. Conditional entropy and shearing identify
the limit using a single wall flow, without measure classification.
\end{abstract}

\section{Statement and arithmetic conventions}\label{sec:theorem}

For a vector-valued cusp form one can ask how its mass is
distributed in space and how much of its polarization survives at
a fixed momentum. The second question is particularly delicate on
a wall, where the two Hamiltonian velocities become proportional.
We shall see that one flow suffices to determine the frame
distribution, while the stabilizer of the momentum may allow
nonscalar polarization.

Let
\[
 G=\mathrm{Sp}_4(\mathbb{R}),\qquad \Gamma=\mathrm{Sp}_4(\mathbb{Z}),\qquad
 K=G\cap\mathrm{O}(4)\simeq\mathrm{U}(2).
\]
Fix $N\ge 1$ and any subgroup
\[
 \Gamma(N)=\ker\bigl(\Gamma\longrightarrow
       \mathrm{Sp}_4(\mathbb{Z}/N\mathbb{Z})\bigr)\subset H\subset\Gamma .
\]
Both inclusions allow equality. For example, the Siegel subgroup
$\Gamma_0(N)$ is defined by vanishing of the lower left block modulo $N$.
We write $X_H=H\backslash G$, $Y_H=X_H/K$ and $X=\Gamma\backslash G$.
Let $m_H,m$ be Haar probabilities on the two frame spaces and
$\bar m_H,\bar m$ their projections to the bases. Both frame spaces
are smooth even when the bases have finite isotropy.

\begin{theorem}\label{thm:que}
Fix an irreducible complex unitary representation $\tau$ of $K$ on $V$,
of dimension $d_\tau$, and a finite set $\Sigma$ of primes containing
all prime divisors of $2N$. Let $f$ run through a sequence of smooth
sections on $X_H$ satisfying
\[
 f(gk)=\tau(k)^{-1}f(g),\qquad \int_{X_H}\|f\|^2\dd m_H=1.
\]
Assume the following conditions.
\begin{enumerate}
\item The constant term at every proper rational parabolic vanishes.
\item The sections are joint eigenvectors of the quadratic and quartic
central operators of \secnum{sec:energy}, with quadratic energy
$E\to+\infty$.
\item For each $p\notin\Sigma$ they are eigenvectors of the two
unramified symplectic Hecke operators $Z$ and $W_2$ of
\secnum{sec:even}. In particular, joint eigenvectors of the full
unramified Hecke algebra at these primes qualify.
\end{enumerate}
Then, against bounded continuous tests,
\begin{equation}
 ff^*\dd m_H\ \longrightarrow\ \frac{I_V}{d_\tau}\dd m_H
 \quad\text{on }X_H,\qquad
 \|f\|^2\dd\bar m_H\ \longrightarrow\ \dd\bar m_H
 \quad\text{on }Y_H .
 \tag{1.1}\label{eq:spatial}
\end{equation}
The first convergence is entrywise, with $*$ denoting Hermitian
transpose. The scalar conclusion holds for arbitrary normalized
joint vectors in a fixed right isotypic space, including linear
combinations across copies.

For any limiting ordered momentum $\Lambda$, all limits of the
positive matrix packets of \secnum{sec:packets} have the form
\begin{equation}
 \begin{gathered}
 \dd\rho(g,\xi)=\dd m_H(g)\dd P(\xi),\qquad
 \dd P(\xi)=\tau(k)B\tau(k)^*\dd\omega(\xi),\quad \xi=k\Lambda k^{-1},\\
 B\ge 0,\quad \tr B=1,\quad B\tau(l)=\tau(l)B\quad(l\in K_0).
 \end{gathered}
 \tag{1.2}\label{eq:polarization}
\end{equation}
Here $K_0$ centralizes $\Lambda$ in $K$ and $\omega$ is the invariant
probability on its $K$-orbit. With the unresolved stabilizer averaged
uniformly, the ordered frame trace converges to $m_H$, including at
both singular walls. The surviving mass and its Haar proportion
satisfy $\lambda=c=1$.
\end{theorem}

Here $\lambda$ is the mass of a vague trace limit and, for
$\lambda>0$, $c$ is the largest Haar coefficient after normalization.
The cusp estimate gives $\lambda=1$ before any appeal to rigidity.
For $c=1$ we must also exclude concentration on proper orbits.

Old and new vectors enter on the same footing. Endoscopic and CAP
forms, in particular Saito--Kurokawa forms, are included whenever
the hypotheses hold. We assume neither genericity nor a Ramanujan
bound and impose no separation from a wall. The level and type stay
fixed. No existence assertion is made for a prescribed type.

\subsection*{The role of the even Hecke equations}

In the full-level spherical case, we treat both
cusps, use entropy in both time directions and analyze the walls
separately. The difficulty in extending that argument appears already
at one prime. A marking for the multiplier-$p$ correspondence $T$
need not descend to $H$. On an enlarged space of level labels the
equations for $Z,W_2$ give $T^2F=uF$, with no reason for $F$ to be
a $T$-eigenvector. This affects three steps of the proof.

First, the two signed components need not remain orthogonal upon
restriction to a cusp. In the common norm of \secnum{sec:level} we derive a recurrence for $F$ itself.
The Klingen polynomial has degree four and depends only on $u$ and
the $Z$-eigenvalue $z$. In the Siegel cusp we multiply the two
quartics to obtain a polynomial of degree eight. One weighted argument
for both recurrences gives tightness and a logarithmic height moment
(Sections~\ref{sec:marks}--\ref{sec:tails}).

Second, we must replace the signed amplifier of the spherical case.
As $p\to\infty$ and $u,s\to1$, where $s=z+1+p^{-2}$, the eigenvalues
of $W_2,W_4$ both tend to zero. The even product $TC_{53}$ has
eigenvalue tending to one there, and every shape in it gives a
saving in the count of returns of flags (\secnum{sec:paths}).

Third, a splitting into symplectic planes stabilizes too many
Lagrangians for the same count to suffice. In place of the first
denominator level used with $T$ in the spherical case, we test the
$T^2$ equation at the second level. Commuting $T$ with $Z$ transfers
the potentially large term to a vector controlled by the $Z$ equation
(\secnum{sec:split}).

To use the last two arguments on a limit, we form positive matrix
packets and retain the Gram matrices of their Hecke translates
(Sections~\ref{sec:packets}--\ref{sec:lifts}). Conditioning on labels shared by the
two lifts to a Hecke cover preserves the equations. Passing to
individual ergodic components need not do so. This distinction is
essential to the entropy and shearing arguments that identify Haar
probability on $X$ for either wall flow
(Sections~\ref{sec:entropy}--\ref{sec:walls}). In \secnum{sec:return}
ergodicity on $X_H$ determines the sheet densities even for nonnormal
$H$, and compact averaging gives \eqref{eq:spatial} from
\eqref{eq:polarization}. Appendix~\ref{sec:appendix} illustrates
the obstructions.

\subsection*{Relation to earlier work}

Rudnick and Sarnak \cite{RS} formulated the quantum unique ergodicity
(QUE) conjecture. On arithmetic surfaces, Lindenstrauss \cite{Lin}
identified the Haar limit up to escape of mass, which Soundararajan
\cite{Sou} ruled out for the modular surface. Brooks and Lindenstrauss \cite{BL} treat joint
quasimodes for the Laplacian and one Hecke operator on compact
congruence surfaces. For vector bundles see Bunke and Olbrich
\cite{BO}. In higher rank the equivariant lift of Silberman and
Venkatesh \cite{SV1} and its extension to degenerate parameters by
Silberman \cite{Sil} relate the available diagonal action to the
limiting spectral parameter. Related packet constructions for split
$\SL_3$ appear in \cite{PWtypes}.

Entropy bounds can force a Haar component, as in the compact examples
of Anantharaman and Silberman \cite{AS}. For the use of Hecke
operators to bound entropy see \cite{SV2,ST}, and for rigidity of
diagonal actions see \cite{EKL,EL}. In our problem the four long root
groups can already account for both signs of expansion on every
wall. They preserve a symplectic splitting, which explains why the
third argument above is needed to obtain full Haar measure.
Related questions of abundant returns on products, concentration on proper
homogeneous orbits, non-escape of mass and equidistribution for lifts on
hyperbolic four-manifolds arise in work of Shem-Tov and Silberman
\cite{STS22,STS} and of de Faveri and Shem-Tov \cite{DFS,DFS26}; in contrast
to those hyperbolic obstructions, the obstruction here is the rational
symplectic splitting preserved by the four long root groups.

On the Siegel modular space, Blomer and Pohl \cite{BP} study sup
norms in rank two. J\"a\"asaari, Lester and Saha \cite{JLS} prove mass
equidistribution for Saito--Kurokawa lifts under the generalized
Riemann hypothesis as the holomorphic weight grows. For families
of varying level and central $L$-values see Kim, Wakatsuki and
Yamauchi \cite{KWY} and Kuga and Tsuzuki \cite{KT}.

For $\GL_2$, Thorner \cite{Thorner} relates effective equidistribution
to Landau--Siegel zeros. Humphries and Thorner \cite{HT} study
arithmetic quantum ergodicity with varying level and Laplace eigenvalue
and restrictions to the modular surface. Guo and Peng \cite{GP}
consider local uniform convergence of pushforward densities in the
level aspect. Brumley, Marshall, Matz and Peterson \cite{BMP26} study
spectral window averages along Benjamini--Schramm convergent sequences
of compact quotients. Our tests are on the fixed spaces $X_H$ and
$Y_H$. We claim no rate uniform in the level. The proof uses no
hypothesis on $L$-functions, automorphic classification or previous
QUE theorem. We invoke neither Ratner's measure classification
\cite{Rat} nor her orbit closure theorem.

\subsection*{Measure conventions}

All spaces are standard Borel and maps are understood modulo null
sets. For disintegration we realize the space as a Borel subset of a
compact metric space. Radon--Nikodym derivatives on a countable dense
rational space of continuous tests containing $1$ give positive
normalized functionals almost surely. Their representing probabilities
are supported on the subset almost surely by integration. Countable
determining classes give uniqueness. Continuity on compactly supported
continuous tests extends invariance from a dense subgroup. Recurrence
follows by disjointness of the iterates of the nonreturning part of a
set, applied also to a countable base. Haar measure on $G$ is
bi-invariant since the adjoint action preserves the nondegenerate
trace pairing.

\subsection{Energy and regularity}\label{sec:energy}

Write $J=\left(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\right)$,
$X^\sharp=J^{-1}X^\tp J$ and
$\frg=\{X:X^\sharp=-X\}$. This Lie algebra is closed under transpose.
Its symmetric and skew subspaces $\frp,\frk$ have Frobenius
orthonormal bases $\mathcal S,\mathcal Z$. We use Lebesgue measure in
these coordinates. The trace pairing identifies $\frg$ with its dual
by changing sign on $\frk$. Put
$R_v f(g)=\left.\frac{d}{dt}\right|_{0}f(g\exp(tv))$.
For $j=2,4$ we take $p_j(\xi)=\tr(\xi^j)$, replace each linear factor
$\tr(\xi v)$ by $-\ii R_v$ and symmetrize the factors. Linearity on
symmetric tensors makes the resulting $D_j$ independent of the
expression for $p_j$. Differentiating conjugation invariance shows
that $D_j$ commutes with every $R_v$. Reversal of symmetrized products
gives formal self-adjointness. In particular
\[
 D_2=-\sum_{S\in\mathcal S}R_S^2+\sum_{Z\in\mathcal Z}R_Z^2,\qquad
 D_2 f=E f,\qquad D_4 f=E_4 f .
\]
These are the joint Maass equations in our convention. On spherical
functions the horizontal symbols on $G/K$ are the indicated power
sums. By irreducibility the compact Casimir
$-\sum_{Z\in\mathcal Z} R_Z^2$ acts by a fixed $\kappa\ge0$.
Thus the full elliptic sum $\mathcal D=-\sum_{v\in\mathcal S\cup\mathcal Z}R_v^2$
acts by $E+2\kappa$. On a fixed type divergence of Laplace energy is
equivalent to $E\to+\infty$.

For a smooth $u$ with $u,\mathcal D u\in L^2$, integration against
$\chi^2u$ and absorption of the mixed term give
\[
 \sum_v\|\chi R_v u\|_2^2
 \le 2\|u\|_2\|\mathcal D u\|_2+C\sum_v\|(R_v\chi)u\|_2^2
\]
for compactly supported cutoffs $0\le\chi\le1$.
For the quotient metric induced by the left-invariant metric, we
use cutoffs equal to one on increasing balls, with first derivatives
tending uniformly to zero. Bounded-length paths lift with matrix and inverse norms
bounded exponentially in the length by the differential inequality
along the path. Closed balls are therefore compact. Lipschitz radial
cutoffs suffice by local smoothing. Passage to the limit gives finite
energy and then the exact integral identity. Thus $E$ is real and
$\|\nabla f\|_2^2=E+2\kappa$.

Induction on word length now gives square integrability of all
ordered right derivatives of $f$. The operator $D_2$ commutes with every such word. Moving compact
derivatives through a word of length $r$ by brackets and using
equivariance at the right end gives combinations of length-$r$
words with constant matrix coefficients. Thus the full elliptic
sum on each word is in $L^2$ and the preceding estimate gives the
next order. Integrating by parts one derivative at a time with the
same cutoffs proves that $E_4$ is real. This argument applies as well
to a fixed finite orthogonal sum of equal compact types.

\subsection{Integral representatives and the even equations}\label{sec:even}

We order the columns as $e_1,e_2,f_1,f_2$, with alternating form
$\langle e_i,f_j\rangle=\delta_{ij}$ and the two coordinate planes
isotropic. The lattice $\Lambda_g=g^{-1}\mathbb{Z}^4$ is self-dual. Euclidean
duality differs from alternating duality by a fixed orthogonal map.
Write $\ell=\ell(\Gamma g)$ for its shortest nonzero length. A rational
similitude $r$ of positive multiplier $m(r)$ acts on the left after
division by $\sqrt{m(r)}$. Its symplectic adjoint is
$r^\sharp=m(r)r^{-1}$. We suppress positive scalars in composing actions.
Write $[r]=r/\sqrt{m(r)}$. At each good prime $p$, meaning
$p\notin\Sigma$, define three weighted lists of integral matrices
modulo left $\Gamma$ by
\[
\begin{array}{c|c|c|c}
 \text{list}&\text{multiplier}&\text{elementary divisors}&
       \text{weight per term}\\ \hline
 T   &p   &1,1,p,p     &p^{-3/2}\\
 Z   &p^2 &1,p,p,p^2   &p^{-2}\\
 W_2 &p^2 &1,1,p^2,p^2 &p^{-3}
\end{array}
\]
A term acts by pullback along left multiplication by $[r]$, with the
level action described below. The second row fixes our convention
for $T_1(p^2)$. Only the last two rows are imposed on $X_H$.

At a fixed multiplier the unscaled target lattices $r^\sharp\mathbb{Z}^4$
are exactly the sublattices $M$ of the prescribed divisors satisfying
$M^\sharp=m(r)^{-1}M$, where the sharp on a lattice means alternating
dual. Indeed the divided form on $M$ is integral unimodular, and
successively splitting off pairs of pairing one gives a symplectic
basis. This also proves transitivity on primitive lines and primitive
Lagrangians by extending a primitive vector and passing to its
symplectic quotient. Thus $T$ corresponds to Lagrangians modulo $p$.
Counting incident lines in two orders gives their number
$d=d_p=(p+1)(p^2+1)$.

After rescaling, $Z$ describes self-dual neighbors whose intersection
has index $p$ on both sides. For an initial lattice $L$ and a neighbor
$M$, the image of $pM$ modulo $pL$ is a line $l$. Integrality and index
show that $L\cap M$ is the inverse image of $l^\perp$. Conversely, a neighbor is obtained by adjoining to this intersection a lift of a fixed generator of $l$ divided
by $p$. The pairing is integral by construction and unimodular by
index. There are $p$ choices modulo the intersection, giving degree
$pd$. Both $T$ and $Z$ reverse by $\sharp$. Their projections
are finite coverings locally preserving Haar measure, as one sees by
following the lattices in a local frame or by using the common finite
index subgroup, which contains a principal congruence subgroup.
Consequently the operators are self-adjoint.

On the principal cover we represent $Z$ and $W_2$ by matrices with
$[r]=r/p$ congruent to $I$ modulo $N$. Rational reduction always uses
denominators prime to $N$. The two sums descend to $X_H$. For their
respective eigenvalues $z=z_p$ and $\omega_2$ we put
\begin{equation}
 u=u_p=\omega_2+(1+p^{-1})z+d p^{-3},\qquad
 s=s_p=z+1+p^{-2}.
 \tag{1.3}\label{eq:us}
\end{equation}
The interpretation of $u$ rests on the following local calculation.

\begin{locallemma}
At fixed multiplier $p^n$ the symplectic elementary divisors classify
the local lattices up to integral symplectic change of basis. Each
shape is preserved by reversal. With the weights above,
\[
 TZ=ZT,\qquad T^2=W_2+(1+p^{-1})Z+d_p p^{-3}I .
\]
\end{locallemma}

The proof is the elementary divisor argument and the reverse count
at the beginning of \secnum{sec:paths}, through the first identity
of \eqref{eq:squares}. They involve only the lattice description above.
Passage to the global lists uses independent reduction at the primes,
which we verify here.

The reduction map
$\Gamma\to\mathrm{Sp}_4(\mathbb{Z}/M\mathbb{Z})$ is onto for every
$M$. Over a prime power ring this follows from the transvections
$x\mapsto x+c\langle v,x\rangle v$. If primitive $x,y$ pair by a unit,
$v=y-x$ and $c=\langle v,x\rangle^{-1}$ send $x$ to $y$. Otherwise
an intermediate vector pairs by units with both, since two proper
hyperplanes do not cover the residue space, even at $2$. Once the
first vector is fixed, the same argument matches two partners of
pairing one. Their difference is perpendicular to the fixed vector.
For a nonunit pairing the target partner plus the fixed vector serves
as intermediate partner. Induction on the symplectic complement
finishes the reduction. All transvections lift with integral parameters,
and the Chinese remainder theorem separates prime powers.

Thus every full-level class of either even type has such a representative,
unique modulo left $\Gamma(N)$. By the local multiplication lemma
the lattices of a given type have a single local normal form. They
are determined modulo $p^2$, and the lifts at $p^2$
can be prescribed to be trivial at $N$. Hence right $\Gamma(N)$ acts
transitively on each list, giving the indicated unramified double
cosets. A right change by $H$ changes the reduction by an element
absorbed on the left by $H$. Conversely, two normalized representatives
equivalent under left $H$ are already equivalent under left $\Gamma(N)$.
Thus the descended sums have the same sheets. Reversal by adjunction
preserves the lists and their level condition, giving real eigenvalues.
For $N=1$ all residue groups are understood to be trivial.

\subsection{A common norm for the level labels}\label{sec:level}

Let $R_N=\mathbb{Z}/N\mathbb{Z}$, $L=\mathrm{Sp}_4(R_N)$ and
$L'=\GSp_4(R_N)$ with unit multipliers. For each $r\in L$ let
$\gamma_r\in\Gamma$ be a lift. The mean over $L$ of
$\|f(\gamma_r g)\|^2$ is precisely the density on $X$ of the projection
of $\|f\|^2\dd m_H$, since each sheet occurs equally often. To allow
multiplier-$p$ steps we enlarge the label set to
\[
 (r,\varepsilon)\in L'\times\{0,1\}^{R_N^\times}.
\]
The vector $F$ has entries $f(\gamma_r g)$ for $r\in L$,
$\varepsilon=0$ and zero elsewhere. Its squared norm is still the
sum of the squared norms divided by $|L|$, so the normalization on
$X$ is unchanged. At $N=1$ no enlargement is needed.

Let $\Delta$ consist of the $[a]$ for positive rational similitudes
$a$ invertible over $\mathbb{Z}[1/p:p\notin\Sigma]$ with multiplier
a positive unit there. This countable group contains $\Gamma$.
Write
\[
 (S_a v)(r,\varepsilon)=v(r\bar a^{-1},\varepsilon),\qquad
 S_a S_b=S_{ba}.
\]
For each $j\in R_N^\times$, define $C_j$ by evaluating $v$ at the label
obtained by flipping bit $j$ and, if its old value was one, replacing
$r$ by $rj^{-1}$. Then $C_j^2=S_{jI}$. These permutations commute
with each other and with all $S_a$. Put
\[
 P_a=S_a\prod_{p\notin\Sigma} C_{\bar p}^{-\ord_p m(a)},\qquad
 L_{[a]}F(g)=P_a F([a]g).
\]
Only finitely many exponents are nonzero. For a positive scalar
unit $c$, $P_{cI}=I$ by the square identity. Two allowed representatives
for a normalized element differ by such a scalar, so we can write
$P_{[a]}=P_a$. The operators on labels are unitary and satisfy
\[
 P_aP_b=P_{ba},\qquad L_{[a]}L_{[b]}=L_{[ba]}.
\]
For $\gamma\in\Gamma$, $L_\gamma F=F$ since $F(\gamma g)_r$
equals $F(g)_{r\bar\gamma}$ on the support. For a rational symplectic
representative, $P_a=S_a$. The square roots $C_j$ implement central
translations independently of any choice of spectral signs.

A sum over left $\Gamma$ representatives now means the weighted sum
of these pullbacks. The equivariance just proved makes it independent
of representatives. Right multiplication of a list by $\Gamma$
permutes its left classes, so the output is equivariant. For a
symplectic list trivial at $N$ on the principal cover the vector
formula at $(r,0)$, $r\in L$, uses terms
\begin{equation}
 F(ag)_{r\bar a^{-1},0},
 \tag{1.4}\label{eq:labelterm}
\end{equation}
where $a$ is a normalized rational symplectic matrix in an arbitrary
full-level list. Indeed, evaluating the principal sum at $\gamma_r g$
and returning to the list gives a left change of basis with reduction
$r\bar a^{-1}$. Off the support all terms vanish. This proves
both eigen-equations on the enlarged vector, including its zero
components.

Reversal is adjunction by unitarity and Haar change of sheets.
The label permutation of a path depends only on its product,
so the full-level multiplication rules hold. In particular the
local multiplication lemma of \secnum{sec:even} gives
\[
 T^2F=uF,\qquad ZF=zF,\qquad u\ge 0.
\]
These identities hold independently at each good prime.

For comparison, a multiplier-$p$ marking $M$ normalizing the reduction
of $H$ gives the label $Mr\bar a^{-1}$ in \eqref{eq:labelterm} for
integral $a$ of multiplier $p$ and argument $[a]g$. Reversal uses
$pM^{-1}$. Both products have marking $pI$ and equal $T^2$, so the
marked operator is normal and its joint eigenvectors with $Z$ satisfy
the even equations. For example $\diag(pI_2,I_2)$ normalizes the
Siegel level. The even markings descend for every $H$. No inverse
label or eigenvalue is needed at primes in $\Sigma$.

\subsection{Compact types and their coefficients}\label{sec:types}

Every irreducible $\mathrm{U}(2)$ type has the form
\[
 \tau=\Sym^m(\mathbb{C}^2)\otimes\det^b,\qquad
 m\in\mathbb{Z}_{\ge0},\quad b\in\mathbb{Z}.
\]
Indeed diagonal circles have integral weights by simultaneous
diagonalization and periodicity. In the complexified derived algebra
put $e=E_{12}$, $f_-=E_{21}$ and $h_0=[e,f_-]$. For a highest
weight vector $v$ of weight $(a,b)$,
\[
 e f_-^i v=i(a-b-i+1)f_-^{i-1}v .
\]
The first zero in the chain gives $m=a-b\ge0$. Connectedness and
irreducibility show that the chain spans the representation and
identify it with the displayed model. Differentiability follows
by integrating against smooth approximate identities whose images
consist of smooth vectors and eventually span. The weights are
$(m-i+b,i+b)$ for $0\le i\le m$. If $-I\in H$, odd $m$ forces the
section to vanish.

For $v,w\in V$ and Haar probability on $K$ we have
\begin{equation}
 \int_K |w^*\tau(k)^{-1}v|^2\dd k
     =\frac{\|w\|^2\|v\|^2}{d_\tau}.
 \tag{1.5}\label{eq:schur}
\end{equation}
Indeed the averaged rank-one matrix commutes with the action and its
trace determines the scalar. In the cusps we shall estimate all
nonconstant radical modes together, irrespective of rank or central
character. No choice of a nonvanishing Fourier coefficient is needed.

\section{The two marks}\label{sec:marks}

A short vector in $\Lambda_g$ may be isolated, or it may belong to
a plane spanned by short vectors. Accordingly we mark a primitive
unoriented line or a primitive Lagrangian in $\mathbb{Z}^4$. In either
case let $E$ be the first coordinate block representing the mark
and $P$ its stabilizer. We give $(\Gamma\cap P)\backslash G$ counting
measure over $X$ relative to $m$ and define a gap $D$ on each space.

For a Klingen mark ($\Kl$) we order the blocks as $e_1,(e_2,f_2),f_1$.
The radical $\cN$ consists of
\[
 n(v,u)=
 \begin{pmatrix}1&v^\tp J&u\\0&I&v\\0&0&1\end{pmatrix},
 \qquad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The cross term in the last coordinate is $v^\tp Jv'$. Put
$l=|g^{-1}e_1|$. Projection of
$\Lambda_g\cap(g^{-1}E)^{\perp_\omega}$ off the line realizes its
symplectic quotient as a Euclidean lattice.
Its area is one by symplectic basis completion. Denote its minimum by
$h$ and put $D=h/l$.

For a Siegel mark ($\Si$) we have $E=\Span(e_1,e_2)$, and the radical
$\cN$ consists of matrices $n(X)$ with identity
diagonal blocks and symmetric upper right block $X$. Denote the
marked plane lattice by $L$ and the minimum of its Euclidean dual
in that plane by $b$. Put $D=b^2$. The perfect alternating pairing
identifies the projection of $\Lambda_g$ perpendicular to the plane
with a rotation of that dual.

In both descriptions $\cN(\mathbb{Z})$ uses integral coordinates. A rotation
in $K$ brings a real Lagrangian to $E$ by extending an orthonormal
plane basis by its complex partners. The remaining matrix preserving
$E$ factors as $n(X)\diag(B,B^{-\tp})$ by the alternating form.
Its inverse on $E$ gives the marked basis in rotated coordinates.
The corresponding line factorization is given below. Both gaps are
invariant under left $\cN$ and the integral Levi group.

For example, the diagonal symplectic lattice of lengths
$h,h,1/h,1/h$ with $0<h<1$ has Klingen gap one at a shortest line
and Siegel gap $h^{-2}$ at the short plane. For the lattice of lengths
$h,1,1/h,1$ the first line has gap $1/h$ and the plane of the first
pair has gap one. Neither gap alone detects both degenerations.

\subsection*{Uniqueness and coverage}

In $\Kl$ one has $h\le 2$ by plane reduction. A vector outside the
symplectic orthogonal has length at least $1/l$. A vector in that
orthogonal outside the line projects to length at least $h$. Thus
$D>10$ makes the mark the unique shortest line. In $\Si$ let $u,w$ be a
reduced plane basis, where $u$ is a minimum and $w$ a shortest lift
of a primitive quotient generator. Write $c$ for the projection
length of $w$ off $u$. Its component along $u$ has length at most
$|u|/2$, so
\[
 c\ge \sqrt{3}\,|u|/2,\qquad b=1/c,\qquad |w|\le 2c.
\]
The middle equality follows from area and planar duality. All
vectors outside the plane have length at least $b$. When $D>10$ the
vectors of length less than $1$ therefore span exactly the marked
plane. Each marked region has $\|F\|^2$ integral at most one.

Conversely, a shortest vector of length $l=\ell$ and a lift of a
shortest vector of length $h$ in its $\Kl$ quotient span a primitive
Lagrangian with $b=1/h$, by planar duality and
minimality of the first vector. If both gaps are at most $R$, then
$h\ge R^{-1/2}$ and $\ell\ge h/R\ge R^{-3/2}$.

\subsection*{Reduction and local charts}
A shortest length is bounded absolutely by translating a ball of
volume greater than one modulo the lattice. We complete a shortest
vector symplectically and reduce the area-one quotient plane.
Reducing a lift along the first vector gives $h\ge\sqrt{3}\,\ell/2$.
After right rotation a representative has the form
\[
 n(v,u)\diag(l^{-1},B,l),\qquad B\in\SL_2(\mathbb{R}),\qquad
 \|B\|+\|B^{-1}\|\le C/h .
\]
Indeed orthogonal symplectic transformations act transitively on unit
vectors, and preservation of the pairing gives the triangular
factorization. Reducing $v$ and then $u$ modulo the integral radical
bounds the representative and its inverse polynomially in
$1+\ell^{-1}$.

These coordinates also prove finite volume. The density is proportional
to $\mathrm{d}v\dd u\,l^4\dd l/l$ times Haar measure on the plane
quotient and rotation, since the three radical entries scale by
$l^{-1},l^{-1},l^{-2}$. The reduced area-one plane has finite area
by integrating $\mathrm{d}x\dd y/y^2$ on $|x|\le 1/2$,
$y\ge\sqrt{3}/2$ in triangular coordinates. These formulas follow
by left invariance first on $\cN$ and then on the Levi, with compact
rotations on the right. For $0<r<1$ the set $\ell\ge r$ is compact
with injective right exponential charts of radius at least $cr^C$.
Indeed, if $\Gamma g\exp v=\Gamma g\exp w$ for a reduced $g$ and
$\|v\|,\|w\|<cr^C$, then $g\exp(v)\exp(-w)g^{-1}$ is integral
and within distance one of $I$, hence equals $I$. Subdividing bounded matrix
coordinates gives a cover by at most $C(r\varepsilon)^{-C}$ charts
of diameter $\varepsilon$ or smaller at the corresponding local
scales, for $0<\varepsilon<1$. Constants $C$ may change.

\subsection*{A preliminary decay estimate}
On each marked space set
\[
 S(T_0)=\int_{D>T_0}\|F\|^2\dd m_{\mathrm{mark}},\qquad T_0\ge10 .
\]
We claim $S(T_0)=O_{N,f}(T_0^{-2})$. Over a Levi and rotation section
the fiber $\cN(\mathbb{Z})\backslash\cN(\mathbb{R})$ has normalized
Haar measure by left invariance. For norms we may pass to the principal
radical lattice $\cN(N\mathbb{Z})$, since $\|F\|^2$ is integral-periodic.
Each component has mean zero there by cuspidality at the conjugate
parabolic. Normalized averages agree under passage to a finite cover.
In either radical a cube of side $N$ is a fundamental region, reducing
the center last in the nonabelian case. Integrating squared differences
over two copies of the cube, joining points by coordinate segments
and applying Cauchy--Schwarz gives the squared Poincar\'e inequality.
On this cube coordinate derivatives are bounded combinations, depending
on $N$, of derivatives by right multiplication in $\cN$.

At a radical element times a Levi representative times a rotation
these become right derivatives in $G$ conjugated by the inverse
Levi and a rotation. In $\Kl$ their coefficients are
$O_N(l/h+l^2)=O_N(1/D)$ on the tail, using $h\le 2$.
In $\Si$ a reduced basis gives inverse Levi norm at most $C/b$ on
the first plane. Its symmetric square costs $O_N(1/D)$. Local sections
suffice, with compact rotation redundancy canceling in integration.
The sum of squared derivatives is rotation invariant. By uniqueness
of the mark its integral on the tail costs at most the global energy
of \secnum{sec:energy}. This proves the claim. Scalar Levi dilation
makes the level sets of $D$ null, giving continuity of $S$.

The constant in this estimate depends on $f$. Its only use will be to
ensure that a maximum is attained in \secnum{sec:tails}. To obtain
a bound uniform in the energy we turn to the two Hecke equations.

\section{A parabolic calculation}\label{sec:parabolic}

We work in the algebra of finite sums on marked frames, so that
the same calculation will apply to singular limits. We use only
good primes. Throughout
Sections~\ref{sec:parabolic}--\ref{sec:tails}, evaluation at $dg$
means the pullback $L_d$, including its permutation of labels.
Consequently changes by the integral marked group and multiplication
by positive scalar units cancel in the formulas. Let $a=a_p$ be the
scalar Levi element
expanding the radical by $(v,u)\mapsto(pv,p^2u)$ in $\Kl$ and by
$X\mapsto pX$ in $\Si$. Explicitly, the diagonals in the respective
block orders are $(p,I,p^{-1})$ and $(\sqrt p I,p^{-1/2}I)$.
In both cases $D(ag)=pD(g)$. Set
\[
 UF(g)=p^{-d_0/2}L_a F(g),\qquad B=U^*,\qquad
 d_0=\begin{cases}4&(\Kl),\\3&(\Si).\end{cases}
\]
The index of $a\cN(\mathbb{Z})a^{-1}$ in $\cN(\mathbb{Z})$ is
$p^{d_0}$. Since $a$
commutes with the integral Levi, its map on the marked quotient is
a $p^{d_0}$-sheeted covering. Thus $U$ is an isometry for marked
Haar measure. Its adjoint is $p^{-d_0/2}$ times the sum at $na^{-1}g$
over left $\cN(\mathbb{Z})$ cosets in $a^{-1}\cN(\mathbb{Z})a$. Consequently
\[
 BU=I,\qquad U^jB^j=Q_j,
\]
where $Q_j$ averages over left $\cN(\mathbb{Z})$ cosets in $a^{-j}\cN(\mathbb{Z})a^j$.
These are orthogonal projections even when the integral group is
not normal in the enlarged group.

The projections at distinct primes commute by integral residue
decomposition. In $\Kl$ the horizontal coordinates combine by the
Chinese remainder theorem, then the central coordinates fill every
residue after a fixed cross term. Also $B$ at one prime commutes
with the projections at all others. For $p$ and $q^j$, the two lists
of fractional factors before $a_p^{-1}$ are
\[
 n_q n_p,\qquad n_p(a_p^{-1}n_q a_p),
\]
where $n_q,n_p$ range over representatives for the $q^j$ and $p$
enlargements. Both lists represent the $pq^j$ enlargement. In the
first horizontal list residues add with coprime denominators. In
the second they form successive digits. Reducing horizontals by
integral left translations changes only the central offset, after
which the same descriptions apply with squared denominators. The
symmetric case uses just the additive list.

\subsection*{The Levi sum}

The integral matrices $M$ of determinant $p$ modulo left
$\SL_2(\mathbb{Z})$ are indexed by their kernel lines modulo $p$.
We put
\[
 \begin{aligned}
 r(M)&=\begin{cases}
  \diag(\det M,M,1)&(\Kl),\\
  \diag(M,M^{-\tp})&(\Si),
 \end{cases}
 & d_1&=\begin{cases}2&(\Kl),\\3&(\Si),\end{cases}\\
 AF(g)&=p^{-1/2}\sum_M p^{-d_1/2}L_{[r(M)]}F(g).
 \end{aligned}
\]
The radical maps are $(Mv,pu)$ and $MXM^\tp$, of lattice indices
$p^{d_1}$. Signs or plane orientation reversal permute the branches
modulo integral Levi transformations.

Before summing the branches, the integral of the sum of squares of
the $p^{-d_1/2}$-weighted terms is $(p+1)\|F\|_2^2$. Indeed the
cover marking the kernel line has degree $p+1$ over the source.
At the target one chooses the opposite line and one of $p^{d_1}$
sheets in the radical. To see this, conjugate the integral radical
by $r(M)$ and intersect the Levi with its conjugate. In $\GL_2$ or
$\SL_2$ the Levi intersection stabilizes a line modulo $p$, of index
$p+1$ in either copy. The radical is included on one side with the
stated index, and both intersections split over the Levi. All sheets
preserve Haar measure. Transposition uses the inverse branches with
the same coefficient.

In either mark $r(M)$ changes $D$ by a factor in $[1,p^2]$.
In $\Kl$, $l$ is divided by $\sqrt p$ and the quotient lattice
transforms in basis coordinates by $\sqrt p M^{-1}$. Inclusions give
factors between $p^{-1/2}$ and $p^{1/2}$ for $h$. In $\Si$ the
dual plane lattice is restricted to an index-$p$ sublattice. Thus
the norm estimates can be used with output restricted to $D>R$,
enlarging the input to $D>R/p^2$ as necessary.

The identities for these sums are
\begin{equation}
 AU=UA,\qquad B^k A=A^*,\qquad
 k=1\ \text{in }\Kl,\quad k=2\ \text{in }\Si .
 \tag{3.1}\label{eq:levi}
\end{equation}
Indeed $M\adj(M)=pI$ induces $a^k$. In $B^k A$, for each $M$ the
$p^{kd_0}$ translations give the inverse branch for $\adj(M)$, with
$p^{d_1}$ distinct translates of equal multiplicity. Applying $r(M)$
by conjugation to the radical lattice enlarged by $a^{-k}$ gives a
group containing the integral lattice, exactly its inverse image
under conjugation by $r(\adj M)$. The equality $kd_0=2d_1$ gives
the coefficient.

\subsection*{Parabolic representatives}
On a $\Gamma$-equivariant section, or a lift carrying a compatible
mark, the two lists are
\begin{equation}
 \begin{aligned}
 \Kl\quad T&=A+A^*,\\
 Z&=U+B+BA^2-(1+p^{-1})I+
              p^{-2}\sum_{u=1}^{p-1}n(0,u/p),\\[2pt]
 \Si\quad T&=U+B+BA,\\
 Z&=A+A^*+p^{-2}\sum_{\rank(X\bmod p)=1}n(X/p).
 \end{aligned}
 \tag{3.2}\label{eq:lists}
\end{equation}
Here group elements denote pullbacks and $X$ runs over
symmetric residues. On arbitrary marked sections these lists
specify particular operators in $P$. Two representatives in $P$ of
the same multiplier and left $\Gamma$ coset differ by $\Gamma\cap P$.
Their Levi cosets and then their left radical translates therefore
suffice to distinguish them.

In $\Kl$ the positive $T$ list consists of $r(M)$, the other of the
reversed list with $p^2$ translates each. For $Z$, the dilation $a$
and its reverse give $1$ and $p^4$ terms. Products of two $M$'s give
each of the $p^2+p$ cyclic index-$p^2$ matrices $L$ once, and $pI$
with multiplicity $p+1$, by intermediate lattices. In $BA^2$ the
scalar contributes $(1+1/p)I$. Each cyclic $L$ gives Levi $r(L/p)$
with $p$ translates of coefficient $p^{-2}$. Indeed after $a^{-1}$
the horizontal residues have denominator $p$, the central ones
$p^2$. Acting by $r(L)$ leaves one horizontal fraction modulo
integers. In diagonal divisor coordinates the other coordinate is
a multiple of $p$ and the center is integral. Clearing that coordinate
changes the center by an integer. The remaining $p$ fractions are
distinct. Multiplying the translated $r(L/p)$ by $p$ in the
four-dimensional representation gives integral multiplier-$p^2$
matrices of rank one modulo $p$, as is immediate for
$L=\diag(1,p^2)$ with the fraction along the first axis. The last
$p-1$ central translates have the same type. The total is
\[
 1+p^4+p(p^2+p)+p-1=pd.
\]

In $\Si$, $T$ has the two dilations ($1$ and $p^3$ terms) and $BA$.
For the latter, $MXM^\tp/p$ modulo integral symmetric matrices has
$p$ possible values, each repeated $p^2$ times. The Levi before
normalization is $\diag(M,pM^{-\tp})$. For $M=\diag(1,p)$ the
surviving fraction is in position $11$ and the matrix is integral
of multiplier $p$. For $Z$, $p\,r(M)$ has rank one modulo $p$.
The reverse contributes $p^3$ terms per $M$. All inverse lists have
the same integral type by symplectic adjunction, including translates
obtained by reversing at the different integral sheets. The rank-one
symmetric translates contribute $p^2-1$ further terms, since each of
$p+1$ image lines admits $p-1$ nonzero multiples. Again the degree
is $pd$. Changes to diagonal divisor coordinates use integral Levi
transformations on both sides. The two $T$ totals are both $d$.
This proves \eqref{eq:lists}.

The lists also act on arbitrary marked sections by transporting the
mark by the matrix on each edge. At the reference mark the chosen
representatives in $P$ fix it. Products have the unmarked counts,
since two products in $P$ in a given left $\Gamma$ class differ
by $\Gamma\cap P$. Equivalently, two paths with the same terminal
lattice give the same transported point after the integral basis
change. Thus the local multiplication lemma of \secnum{sec:even}
gives self-adjointness and commutation of $T,Z$ also on marks.

\subsection*{Eliminating the sign}

Suppose first that $TF=tF$ and $ZF=zF$. With $s=z+1+p^{-2}$,
equations \eqref{eq:levi} and \eqref{eq:lists} give
\[
 \begin{aligned}
 \Kl\quad tBF&=(1+B)A^*F,& sBF&=(1+B^2+(A^*)^2)F,\\
 \Si\quad tBF&=(1+B^2+A^*)F,& (s-2)B^2F&=(1+B^2)A^*F .
 \end{aligned}
\]
Averaging by $B$ after any of the fractional central or symmetric
translations in \eqref{eq:lists} gives $B$ again. In $\Kl$ we also
used $B^2 A^2=(A^*)^2$. Since $B$ commutes with $A^*$, elimination
yields
\begin{equation}
 \begin{gathered}
  \sum_{i=0}^4 c_i B^iF=0,\\
  (c_0,\ldots,c_4)=
  \begin{cases}
   (1,2-s,2-2s+t^2,2-s,1)&(\Kl),\\
   (1,-t,s,-t,1)&(\Si).
  \end{cases}
 \end{gathered}
 \tag{3.3}\label{eq:recurrence}
\end{equation}
The polynomials are $(1+B)^2(1+B^2-sB)+t^2B^2$ and
$(1+B^2)(1+B^2-tB)+(s-2)B^2$, respectively. No eigenvalue
has been divided out.

Now suppose only that $T^2F=uF$ and $ZF=zF$. For $u>0$ we form
$(F\pm TF/\sqrt u)/2$ at this one prime, in the enlarged level space
or on the full finite-norm transported mark space. These vectors have
$T$-eigenvalues $\pm\sqrt u$ when nonzero, and satisfy the same
$Z$ equation. For $u=0$ self-adjointness gives $TF=0$. The signed
recurrences also hold upon pulling a base section to a mark.
The Klingen polynomial is common to both signs. In the Siegel case
the two polynomials in the same shift commute, and their product is
\[
 (1+sX^2+X^4)^2-uX^2(1+X^2)^2.
\]
By linearity the original section satisfies
\begin{equation}
 \begin{gathered}
 \sum_{i=0}^{8} c_i B^i F=0,\\
 (c_0,\ldots,c_8)=
 \begin{cases}
 (1,2-s,2-2s+u,2-s,1,0,0,0,0)&(\Kl),\\
 (1,0,2s-u,0,s^2+2-2u,0,2s-u,0,1)&(\Si).
 \end{cases}
 \end{gathered}
 \tag{3.4}\label{eq:evenrec}
\end{equation}

For either choice of $t$ with $t^2=u$, write the spin polynomial as
$\prod_r(1-rX)$ with $r=x,x^{-1},y,y^{-1}$. It suffices to take
$x+x^{-1},y+y^{-1}$ of sum $t$ and product $s-2$. The Klingen factors
have parameters $xy,x/y,y/x,1/(xy)$. The even Siegel polynomial in
$X^2$ uses the squared spin parameters. These identities hold with
multiplicities. All subsequent estimates use \eqref{eq:evenrec}
on the original section.

\section{Uniform bounds on nonconstant radical modes}\label{sec:modes}

Two applications require a bound for $A,A^*$ on the orthogonal
complement of $Q_\infty=\lim_j Q_j$. The first concerns the mass
above a prescribed gap. The second, in \secnum{sec:lifts}, concerns
a finite-norm section over a possibly singular measure. In both cases
we shall use only unitary changes of sheets and orthogonal projections.
The strong limit $Q_\infty$ projects onto the
intersection of the decreasing ranges. On the marked Haar space it
annihilates the cuspidal input after any finite-norm gap cutoff.
Indeed vectors in the intersection are invariant under all the
enlarged fractional lattices with their label action. Translations
with coordinates in $N$ times the fractional grids reduce to the
identity at $N$, have multiplier one and hence act trivially on labels.
Their union is dense in $\cN(\mathbb{R})$ since $p$ is good.
Local continuity of translations in $L^2$ on lifts, followed by
convolution, makes each component constant on the principal radical
fiber. Orthogonality follows from the zero mean in \secnum{sec:marks}
on that cell. Gap cutoffs commute with every $Q_j$. In the counting
model of \secnum{sec:lifts} we instead exclude this summand by a
shift in the gap.

At the prime $p$ let
\[
 \Pi_{p,0}=I-UB,\qquad \Pi_{p,j}=U^j\Pi_{p,0} B^j=Q_j-Q_{j+1}.
\]
Telescoping gives an orthogonal decomposition of $I-Q_\infty$.
The unitary part $\bigcap_j\im U^j$ is preserved by $A$ since $A$
commutes with $U$, and by $A^*$ by \eqref{eq:levi}. On $\im \Pi_{p,0}$,
$B^{k+1} A=A^* B=0$. On $\im \Pi_{p,j}$ the output of $A$ is the $U^j$
translate of the same operation on $\im \Pi_{p,0}$, occupying only levels
$j$ through $j+k$. It suffices to bound
\[
 \Pi_{p,0} B^i A \Pi_{p,0},\qquad 0\le i\le k .
\]
The last operator is adjoint to the first.

We isolate the estimate that allows us to work with either measure.
For both measures the pullbacks, including transport, satisfy
$\int_E\|L_d w\|^2=\int_{dE}\|w\|^2$ in local lifts. We verify this
for the singular case in \secnum{sec:lifts}.

\begin{branchlemma}
Suppose the pullbacks compose as in \secnum{sec:level} and satisfy
the preceding change of variables. For a square-integrable section $F$
let $y_M=p^{-d_1/2}L_{[r(M)]}F$ on the cover marking the kernel line
of $M$. Then
\[
 \sum_M\|B y_M\|^2\le\sum_M\|y_M\|^2=(p+1)\|F\|^2 ,
\]
where the sums of squares are integrated over the marked base.
For $i\in\{0,1\}$ suppose that for all $F\in\im\Pi_{p,0}$ the
outputs $\Pi_{p,0}B^i y_M$ lie in the ranges of orthogonal projections
$R_M$ with $\sum_M R_M\le 2I$ on $\im\Pi_{p,0}$. Then
\[
 \|\Pi_{p,0} B^i A \Pi_{p,0}\|^2\le 2(p+1)/p .
\]
\end{branchlemma}

\begin{proof}
The two projections of the kernel-line cover have degrees $p+1$
and $(p+1)p^{d_1}$ by \secnum{sec:parabolic}. Changing sheets at
the target cancels $p^{-d_1}$ and gives the equality. The integral
Levi permutes the lines, the radical fixes them and $a$ commutes
with the Levi. Thus the covering defining $U$ still has degree
$p^{d_0}$ with this label attached. On the list of branches $U$
is again an isometry, and its adjoint $B$ is a contraction.

For the projections we work over a measurable fundamental set for
the discrete Levi action on the $\cN$-coset base, retaining rotations.
Each $y_M$ is invariant under $r(M)^{-1}\cN(\mathbb{Z})r(M)$.
Indeed $L_{[r(M)]n}F=L_{[r(M)]}F$ whenever $r(M)nr(M)^{-1}$
is integral in the radical. These groups lie
between $\cN(\mathbb{Z})$ and $a^{-k}\cN(\mathbb{Z})a^k$. For each
finite calculation we pass to the normal core of the integral radical
in the fractional group in use, allowing the central denominator to
grow quadratically. This core has finite index, being the intersection
of finitely many conjugates. With counting measure normalized over the
original quotient, the change of sheets makes each translation unitary
on this cover. Averaging over a finite subgroup of the resulting
quotient is therefore orthogonal projection, with repetitions from
stabilizers counted.

Finally, if $z_M\in\im R_M$ and $\sum_M R_M\le 2I$, duality and
Cauchy--Schwarz give $\|\sum_M z_M\|^2\le 2\sum_M\|z_M\|^2$.
Applying this to the projected outputs for input $\Pi_{p,0}F$ and
restoring $p^{-1/2}$ proves the bound.
\end{proof}

\subsection*{The symmetric radical}
For $\Si$ the characters of the finite fractional translation quotient
are symmetric forms $Y$ modulo $p^j$ via $\tr(YX)$, since $2$ is
invertible. On the denominator-$p$ subgroup a branch sees
$X\mapsto MXM^\tp$ modulo $p$, so output frequencies have the form
$M^\tp YM$. For a primitive output, meaning nonzero reduction modulo
$p$, there is at most one possible kernel line of $M$, since it lies
in the kernel of this nonzero form. For the middle term $BA$, the
output frequency $H$ satisfies $M^\tp YM=pH$, whence
\[
 \adj(M)^\tp H\adj(M)=pY .
\]
These congruences use just one extra power before division.
Equivalently, the branch after $B$ is invariant under translations by
$\adj(M)X\adj(M)^\tp/p$ for integral symmetric $X$, by moving the
translation through $a^{-1}$ and $r(M)$. Thus a primitive $H$ vanishes
quadratically on the image line of $\adj(M)$, the kernel line of
$M$ modulo $p$. A nonzero binary quadratic has at most two such
lines. Primitive projection retains the output character or discards
it. Consequently the sum of branch range projections on the primitive
output is bounded by $2I$.

\subsection*{The Heisenberg radical}
In $\Kl$ each branch is invariant under center $1/p$ and under
$(v/p,0)$ for $v$ on its kernel line modulo $p$. Any integral lift
works because the central correction is absorbed by center $1/p$.
We decompose according to the characters of the center of denominator
$p^2$. On the
center-$1/p$ invariant part write the character at $u/p^2$ as
$\exp(2\pi\ii m u/p)$ for $m$ modulo $p$. Horizontal translations
$W(v)$ by $v/p$ are well defined there because the commutators with
integral translations have center in $p^{-1}\mathbb{Z}$. With the sign
depending on the convention for left translation, they satisfy
\[
 W(v)W(w)=\exp(\pm 2\pi\ii m v^\tp Jw/p)\,W(v+w).
\]
For $m=0$ the horizontal plane acts by ordinary characters. The trivial
one is removed by $\Pi_{p,0}$, and every other one is trivial on just one
line. For $m\ne 0$ the sum of the $p+1$ line projections is
\[
 I+p^{-1}\sum_{v\in\mathbb{F}_p^2}W(v).
\]
The second summand is a self-adjoint involution. In its square the
coefficient at $w$ is the average of the character of $v$ paired
with $w$, zero unless $w=0$, where it is one. This gives the bound
$2I$ also in this case.

\subsection*{The cutoff estimate}

The branch norm lemma bounds the squared norm of the first diagonal
and, in the Siegel case, the middle diagonal by $2(p+1)/p$.
Adjunction gives the same bound for the last. There are at most
three diagonals, so $A$ and $A^*$ are uniformly bounded on the
complement of $Q_\infty$. In \eqref{eq:lists} finite translation sums have norm
bounded by their total absolute weight on the finer cover.
This bounds $T,Z$ on the complement of $Q_\infty$. Since
$U,B,A,A^*$ reduce this complement, $T$ preserves it and the
bound holds for $T^2$ as well.

For output $D>R$ every input of a $T$ or $Z$ branch has gap
$>R/p^2$. For $BA^2$, $B$ decreases the evaluation gap by a factor
$p$ and $A$ cannot decrease it. Thus inputs to $T^2$ have gap
$>R/p^4$. After cutting off the input there, we apply the bounds
and the two eigen-equations on the original section to obtain
\begin{equation}
 (1+u+|s|)\sqrt{S(R)}\le C\sqrt{S(R/p^4)}
 \qquad (R/p^4\ge 10).
 \tag{4.1}\label{eq:cutoff}
\end{equation}
The same norm estimate without cutoffs holds on the entire marked
space for a finite-norm joint vector of $T^2,Z$ annihilated by
$Q_\infty$.

\section{Weighted shifts for both tails}\label{sec:tails}

The recurrence \eqref{eq:evenrec} relates different heights at one
prime. To exploit it at many primes we must allow for mass on levels
already divisible by many of them. The weight assigned to a shift
will depend both on the change of height and on the number of primes
at which the shift is possible.

We prove \eqref{eq:tail} for both marks. Let
$\delta=1/100$ and $b=10^6$, and write
\[
 F_0(R)=R^{-\delta}(1+\log R)^b .
\]
If $S$ is nonzero, $S/F_0$ attains a positive maximum on $[10,\infty)$
by \secnum{sec:marks}. Suppose the maximizing $R$ is sufficiently
large in terms of $b$ and $\Sigma$. We consider the good primes
$\sqrt P\le p\le P$, where $P=R^{1/40}$.
There are at least $cP/\log P$ such primes for large $P$. Indeed
$\binom{2n}{n}\ge 4^n/(2n+1)$, and each prime contributes a power at
most $2n$ by the factorial valuation formula. The assertion follows
with $n=\lfloor P/2\rfloor$ after discarding the primes below
$\sqrt P$ and any fixed exceptions.
Since $R/P^8=R^{4/5}$, maximality and \eqref{eq:cutoff} give
\[
 1+u+|s|\le C\left(\frac{F_0(R/p^4)}{F_0(R)}\right)^{1/2}
 \le Cp^{2\delta},\qquad |c_i|^2\le Cp^{8\delta}.
\]
Here $F_0(R/p^4)/F_0(R)\le p^{4\delta}$ because the logarithmic factor
decreases. The coefficient bound follows from \eqref{eq:evenrec}
for both marks.

The logarithmic derivative of $F_0$ at $R$ determines the weights.
We put
\[
 \sigma=\delta-\frac{b}{1+\log R},\qquad
 w_{p,i}=|c_i|^2 p^{+\sigma i},\qquad 0\le i\le 8 .
\]
For large $R$, $0<\sigma<\delta$, so
$w_{p,i}\le Cp^{8\delta+8\delta}=Cp^{16\delta}$.
For integers $d'$ with $1\le |d'|\le 8$, put $x=d'\log p/(1+\log R)$.
Then $1/81\le |x|\le 1/4$ for large $R$. From
$\log(1+x)-x\le -x^2/3$ it follows that
\begin{equation}
 \frac{F_0(Rp^{d'})}{F_0(R)}
 =p^{-\sigma d'}\exp\bigl(b(\log(1+x)-x)\bigr)
 \le p^{-\sigma d'}\exp(-\kappa b),\qquad
 \kappa=\frac{1}{3\cdot 81^2}.
 \tag{5.1}\label{eq:tangent}
\end{equation}
The identity follows by writing $-\delta d'\log p+bx=-\sigma d'\log p$,
so the same bound holds for shifts in either direction.

We group the primes in dyadic intervals $(L/2,L]$ and simultaneously
sort each $\max(1,w_{p,i})$ into dyadic intervals open on the left,
using the singleton $\{1\}$ at the bottom. Some group has
$n\ge cP/(\log P)^{10}$ members, since the eight variable weights
and the prime each use $O(\log P)$ intervals. Let $\widehat w_i$
be the upper endpoints for the weights, with $\widehat w_0=1$. Thus
\[
 w_{p,i}\le \widehat w_i\le 2\max(1,w_{p,i}),\qquad
 \widehat w_i\le CP^{16\delta}=o(n).
\]

We decompose the marked function by the commuting level projections
$\Pi_{p,e_p}$ of \secnum{sec:modes} at the selected primes, where
$e=(e_p)$ is a vector of nonnegative integers. Let $M_e(R)$ be the
squared norm of this part on $D>R$. For a function only locally
square integrable on the marked space we first cut below all thresholds
in use. Cutoffs commute with the projections, and the constant terms
vanish. Hence $\sum_e M_e(R)=S(R)$. Write
\[
 b_i(e)=\#\{p:e_p\ge i\},\qquad b_0(e)=n .
\]
For each $e$ we choose $j$ maximizing $\widehat w_j b_j(e)$, preferring zero
in ties. Thus $\widehat w_j b_j(e)\ge n$ and $b_j(e)>0$. If $j\ne 0$ then
$\widehat w_j>1$, so the singleton convention gives $w_{p,j}\ge \widehat w_j/2$
for every selected $p$. For $j=0$ the weight equals one. In particular
$c_j$ never vanishes for the chosen index.

For each of the $b_j(e)$ primes with $e_p\ge j$, we apply
\eqref{eq:evenrec} at output level $e_p-j$ on $D>Rp^j$, leaving
the other levels unchanged. Writing $\chi_L$
for multiplication by $\one_{\{D>L\}}$, we have
\[
 \chi_L B^i=B^i\chi_{L/p^i},\qquad
 \|\chi_L B^i f\|=\|\chi_{L/p^i}f\|
 \quad\text{on levels at least }i .
\]
Indeed $B$ evaluates at $na^{-1}g$ of gap $D(g)/p$. It removes one
level isometrically on the range of $U$, and the cutoffs preserve
levels. The only input to the $i$-term is therefore
\[
 e'=e+(i-j)\one_p,\qquad e'_p=e_p-j+i\ge i,\qquad
 D>Rp^j/p^i=Rp^{j-i},
\]
where $\one_p$ denotes the unit index. The $j$-term sees exactly
the threshold $R$. All needed gaps exceed $R/P^8$, so this common
lower cutoff can be inserted before projection. Moving the $j$-term
to the other side and applying Cauchy--Schwarz gives
\begin{equation}
 M_e(R)\le 8\sum_{i\ne j}|c_i/c_j|^2
             M_{e+(i-j)\one_p}(Rp^{j-i}).
 \tag{5.2}\label{eq:shift}
\end{equation}

We average \eqref{eq:shift} over the $b_j(e)$ eligible primes and
then sum over $e$.
For a fixed ordered pair $i,j$, a resulting $e'$ has at most
$b_i(e')$ possible primes, each determining $e$ uniquely. Only one
coordinate changed, so $b_i(e')\le b_i(e)+1$. By maximality and
$\widehat w_i\le n\le \widehat w_j b_j(e)$,
\[
 \widehat w_i b_i(e')\le \widehat w_i(b_i(e)+1)\le 2\widehat w_j b_j(e).
\]
The input threshold in \eqref{eq:shift} contributes the tangent
power $p^{\sigma(i-j)}$. The positive exponent in the weight gives
the exact identities
\[
 \left|\frac{c_i}{c_j}\right|^2p^{\sigma(i-j)}
   =\frac{w_{p,i}}{w_{p,j}},\qquad
 \left|\frac{c_i}{c_j}\right|^2
   =\frac{w_{p,i}}{w_{p,j}}p^{\sigma(j-i)} .
\]
For $b_i(e')>0$ the coefficient per preimage in the sum is at most
\[
 \frac{8}{b_j(e)}\left|\frac{c_i}{c_j}\right|^2
 \le\frac{16\widehat w_i}{\widehat w_j b_j(e)}p^{\sigma(j-i)}
 \le\frac{32 p^{\sigma(j-i)}}{b_i(e')}.
\]
Let $p_*$ minimize $p^{j-i}$ among the primes of the group. It is
the smallest prime if $j>i$ and the largest if $j<i$. We enlarge every
region for the pair to $D>Rp_*^{j-i}$. Since $p,p_*$ lie in the
same dyadic interval,
\[
 p^{\sigma(j-i)}\le 2^{8\delta}p_*^{\sigma(j-i)}.
\]
After summing over the preimages and $e'$ the contribution is bounded
by $32\cdot 2^{8\delta}p_*^{\sigma(j-i)}S(Rp_*^{j-i})$.
Maximality at $R$ and \eqref{eq:tangent} with $d'=j-i$ give
\[
 p_*^{\sigma(j-i)}\frac{S(Rp_*^{j-i})}{S(R)}
 \le p_*^{\sigma(j-i)}p_*^{-\sigma(j-i)}\exp(-\kappa b)
 =\exp(-\kappa b).
\]
This cancellation is exact for both signs of $j-i$. There are at most
$9\cdot8=72$ ordered pairs. We obtain
\[
 S(R)\le 72\cdot32\cdot 2^{8\delta}\exp(-\kappa b)S(R).
\]
The multiplier is less than one even using
$\exp(x)\ge x^5/120$ at $x=\kappa b$. This contradicts positivity
and confines the maximizing $R$ to a bounded interval depending
only on $\Sigma$. This gives the following estimate.

\begin{tailprop}
Under the hypotheses of Theorem~\ref{thm:que}, with $\delta=1/100$
and $b=10^6$,
\begin{equation}
 S(R)\le CR^{-\delta}(1+\log R)^b
 \qquad(R\ge 10,\ \text{both marks}).
 \tag{5.3}\label{eq:tail}
\end{equation}
Here $C$ depends only on $\Sigma$. The projected probabilities are
tight, $\lambda=1$, and every fixed positive power of
$\log^+(1/\ell)$ is uniformly integrable.
\end{tailprop}

\begin{proof}
On the bounded interval just obtained, $S\le1$ by uniqueness of
each mark and $F_0$ has positive minimum. Thus $S/F_0$ is bounded
there, hence everywhere by maximality.

By \secnum{sec:marks} the probability of $\ell<R^{-3/2}$ is at most
twice this bound. Let $H_1$ and $H_2$ be the largest reciprocals of
a primitive line length and a primitive Lagrangian area, respectively.
Plane reduction gives $H_1=1/\ell$ and $H_2\le 2/\ell^2$. Consequently
\[
 \Pr_f\{\max(H_1,H_2)>L\}
 \ll L^{-\delta/3}(1+\log L)^b,\qquad L\ge 2.
\]
Halving the exponent absorbs the logarithmic factor. Compactness of
the sets $\ell\ge r$ now gives tightness and $\lambda=1$. Integrating
the tail bound for $H_1$ gives uniform integrability of every fixed
positive power of $\log^+(1/\ell)$.
\end{proof}

\section{Positive matrix packets and transport}\label{sec:packets}

Having excluded escape in the base, we can lift the measures to
momentum space without losing mass. Let $h=E^{-1/2}$ and let $b$
be a real smooth compactly supported $\Ad(K)$-invariant function
on $\frg$ with $\int b^2=1$. In dimension ten we put
$b_h(v)=h^{-5/2}b(v/\sqrt h)$ and
\[
 \begin{aligned}
 J_h(g,\xi)&=(2\pi h)^{-5}\int_{\frg}e^{-\ii\tr(\xi v)/h}
                 b_h(v)f(g\exp v)\dd v,\\
 \dd\rho_h(g,\xi)&=J_h(g,\xi)J_h(g,\xi)^*\dd m_H(g)\dd\xi .
 \end{aligned}
\]
Plancherel and right invariance give total trace one. Integrating in
$\xi$ replaces $ff^*$ at $g$ by its $b_h^2$ average at $g\exp v$.
Thus the spatial marginals differ entrywise on any bounded Lipschitz
test by $O(\sqrt h)$ times its Lipschitz constant. Shortest lengths
change by factors $\exp(O(\sqrt h))$, so \eqref{eq:tail} gives spatial
tightness and the logarithmic moment bound. The second momentum
moment in Frobenius norm is bounded. Indeed differentiation of the packet
input in $v$ reduces the estimate to
\[
 h\|\nabla b_h\|_2=O(\sqrt h),\qquad h^2(E+2\kappa)=O_\tau(1).
\]
The exponential differential on the bump support uses bounded
combinations of right derivatives. Hence there are subsequential
limits of the trace and matrix measures, with each entry dominated
in variation by the trace.

In a skew unit direction $Z$ differentiation acts at $g\exp v$ as
$R_Z$ plus right derivatives with coefficients $O(\|v\|)$. The first
term has norm at most $\sqrt\kappa$, so the corresponding scaled
derivative of the packet input has norm $O_\tau(\sqrt h)$. Thus the
skew second moments tend to zero and every limit is supported on
symmetric $\xi$. We have exact covariance
\[
 J_h(gk,k^{-1}\xi k)=\tau(k)^{-1}J_h(g,\xi).
\]
Taking orbits on the horizontal limit gives a matrix measure in the
associated bundle over the cotangent space, with finite isotropy
understood on the base. All calculations take place on $X_H$.

\subsection{A test operator on the group}\label{sec:test}

For a smooth compactly supported matrix test $a$ on $X_H\times\frg$
define
\[
 \begin{aligned}
 \widehat a(g,w)&=(2\pi)^{-10}\int_{\frg} e^{-\ii\tr(\xi w)}
                         a(g,\xi)\dd\xi,\\
 Q_h(a)f(g)&=\int_{\frg}\chi(\sqrt h\, w)\widehat a(g,w)
                         f(g\exp(hw))\dd w ,
 \end{aligned}
\]
where $\chi$ is smooth, supported in a fixed ball and equal to one
near zero. Integration by parts in $\xi$ gives rapid decay in $w$
uniformly in $g$ for any fixed number of $g,w$ derivatives of
$\widehat a$. Our convention is $\langle u,v\rangle=\int u^*v\dd m_H$. We claim
\begin{equation}
 \int\tr(a\dd\rho_h)=\langle f,Q_h(a)f\rangle+O_a(\sqrt h).
 \tag{6.1}\label{eq:packet}
\end{equation}
We expand $J_h^*aJ_h$ with variables $v$ for the conjugated factor and
$v+hw$ for the other. After frequency integration and changing the
center from $g$ to $g\exp v$, the expression becomes
\[
 \int b_h(v)b_h(v+hw) f(g)^*\widehat a(g\exp(-v),w)
      f(g\exp(-v)\exp(v+hw))\dd m_H(g)\dd v\dd w .
\]
Beyond the cutoff the error is smaller than every power of $h$ by
decay, Cauchy--Schwarz and right invariance. Replacing the symbol by
$\widehat a(g,w)$ costs $O(\sqrt h)$ by its derivative bounds.
The distance between $\exp(-v)\exp(v+hw)$ and $\exp(hw)$ in a fixed
local metric is $O(\|v\|h\|w\|)$ by smoothness and equality when
either $v$ or $hw$ vanishes. Moving between them in the argument of
$f$ costs at most this length times the full $L^2$ gradient norm,
by integration along the path and Haar invariance. This gives
$O_\tau(\sqrt h\,\|w\|)$ in $L^2$. Finally
$\int b_h(v)b_h(v+hw)\dd v=1+O(\sqrt h\,\|w\|)$ by the $L^2$
translation estimate. Fourier decay makes all errors integrable,
proving \eqref{eq:packet}.

Write $P_j=h^jD_j$ for $j=2,4$. Then
\begin{equation}
 \begin{aligned}
 Q_h(a)P_j&=Q_h(ap_j)+O_a(h),\\
 (\ii/h)[P_j,Q_h(a)]&=Q_h(\cL_j a)+O_a(h),\\
 \cL_j a(g,\xi)&=\left.\frac{d}{dt}\right|_{0}
        a(g\exp(t v_j(\xi)),\xi),\\
 v_2(\xi)&=2\xi,\qquad v_4(\xi)=4\xi^3 .
 \end{aligned}
 \tag{6.2}\label{eq:commute}
\end{equation}
The errors on smooth inputs are bounded by the indicated constants
times the $L^2$ norm. For a word in $-\ii hR_X$ applied to $f$ before
evaluation at $g\exp(hw)$, we work in the $w$ chart. Differentiating
$\exp(hw)\exp(thX)$ there shows that each factor acts as $-\ii$
times a vector field with coefficients smooth in $hw$ and equal to
$X$ at zero. We integrate by parts onto
$\chi(\sqrt h\, w)\widehat a(g,w)$. The constant coefficient term
gives multiplication by the product of the $\tr(\xi X)$.
All other terms contain a coefficient difference $O(h\|w\|)$,
a coefficient derivative $O(h)$ or a cutoff derivative supported
where $\|w\|\gg h^{-1/2}$. Integration of the kernel suprema in $w$
gives $O(h)$ on $L^2$ by rapid decay and right invariance. This
proves the first formula also for individual words.

For the commutator, conjugation invariance of the defining tensor
makes $P_j$ commute with right translation. The remaining terms
differentiate the multiplier $\widehat a$ by the product rule.
Terms with two or more derivatives on it are $O(h)$ after division
by $h$ by the word estimate. For a single derivative, $\ii/h$ cancels
$-\ii h$. Acting on $g\mapsto f(g\exp(hw))$, each remaining $R_X$
becomes $R_{\Ad(\exp(-hw))X}$ on $f$ at the translated point.
These coefficients are smooth in $hw$, and the same integration by
parts allows replacement by their values at zero at cost $O(h)$.
Summing the possible positions of the single derivative gives the
trace-gradient of $p_j$ in \eqref{eq:commute}, since odd powers
of $\xi$ are infinitesimally symplectic. The center acts by scalar
differential expressions on every entry. The calculation uses only
the group chart at the identity and requires no uniform injectivity
radius on the quotient.

\subsection{Conditional flows on the limiting shell}\label{sec:flows}

Let $e_{j,h}$ be the real eigenvalues of $P_j$, so $e_{2,h}=1$.
On a convergent packet subsequence we first test with a nonnegative
scalar times the identity of positive limiting integral. By
\eqref{eq:packet} and \eqref{eq:commute}, the expectation of
$Q_h(a)P_4$ is bounded and equals $e_{4,h}$ times the expectation
of $Q_h(a)$, whose limit is positive. Thus $e_{4,h}$ is bounded, and
we may pass to a subsequence with limits $e_j$.
The commutator expectations vanish by formal adjointness, compact
spatial support and the eigen-equations. Thus any such limit satisfies
\[
 \supp\rho\subset\{(g,\xi):\xi\in\frp,\ p_2(\xi)=1,\ p_4(\xi)=e_4\},
 \qquad \int\tr((\cL_j a)\dd\rho)=0 .
\]
Indeed the product formula gives zero integral of every scalar test
times $p_j-e_j$, hence of nonnegative tests times $(p_j-e_j)^2$
against the trace. Both flows keep $\xi$ fixed and are complete.
Composing tests with each flow and differentiating proves invariance
entry by entry. On the shell this is parallel transport along the
horizontal geodesics in the moving frame, including when ordered
eigenspaces merge.

A symmetric element of $\frg$ anticommutes with the complex structure.
An orthonormal basis of the positive eigenspaces together with its
complex partners, completed on the complex kernel, gives the ordered
diagonal
\[
 \Lambda=\diag(x,y,-x,-y),\qquad x\ge y\ge0,\qquad 2(x^2+y^2)=1 .
\]
The two power sums $2(x^2+y^2)=1$ and $2(x^4+y^4)=e_4$ determine
the ordered pair of squares. The momentum shell is therefore a single
$K$-orbit, and by covariance the trace marginal is its uniform
probability $\omega$. We disintegrate the trace over $\xi$ and use
the matrix densities against it. Testing also against functions
of $\xi$ gives both flow invariances of the conditional laws almost
everywhere, first at rational and then at all times.

For $k^{-1}\xi k=\Lambda$, right translation of the conditional laws
by $k$ carries the velocities to $2\Lambda,4\Lambda^3$. In the first
two diagonal coordinates their determinant is
\[
 \det\begin{pmatrix}2x&4x^3\\2y&4y^3\end{pmatrix}
       =8xy(y^2-x^2).
\]
They span the Lie algebra of the positive diagonal group $A_0$ for
$x>y>0$. The rank drops to one precisely at $y=0$ and $x=y$, where
the respective generators, up to scale, are
\begin{equation}
 H_K=\diag(1,0,-1,0),\qquad H_S=\diag(1,1,-1,-1).
 \tag{6.3}\label{eq:walls}
\end{equation}
Both are available in the regular case. Almost every conditional
trace probability has finite logarithmic moment by \eqref{eq:tail}
and disintegration. It remains to recover the Hecke equations on its
projection to $X$. We do this before choosing an ordered frame, so
no continuity of the eigenvectors at a collision is required.

\section{Retaining the equations on common parts}\label{sec:lifts}

The diagonal measures alone lose the cancellation in a Hecke
equation. We therefore retain every pairwise inner product on the
countable orbit under $\Delta$ of \secnum{sec:level}. We work
first on $X\times\frg$, with $\Delta$
acting on lifted frames and leaving the auxiliary variable $\xi$
unchanged, then on $X$. Write $\nu$ for the projected trace probability
and also for its locally finite counting lift to the group, suppressing
$\xi$ from the notation.
Write $\nu_r(E)=\nu(rE)$ for
$r\in\Delta$. A strictly positive weighted sum of the $\nu_r$, with
weights small enough for finiteness on a compact exhaustion, gives
a locally finite dominating measure $\theta$. It is quasi-invariant under $\Delta$ because composition
permutes the translates. Write $J_d$ for the density of $E\mapsto
\theta(dE)$ with respect to $\theta$ for $d\in\Delta$.

\subsection*{Lifted equations}
We will use the following data for the frame limit and for the
conditional probabilities specified below.
\begin{itemize}
\item For almost every $g$ there are vectors $v_r(g)$, $r\in\Delta$,
in a common Hilbert space at $g$, of squared norms
$\mathrm{d}\nu_r/\mathrm{d}\theta$. Their Gram matrices satisfy
\[
 G_{r,s}(dg)J_d(g)=G_{rd,sd}(g),\qquad
 v_{\gamma r}=v_r\quad(\gamma\in\Gamma).
\]
\item The $T^2,Z$ sums on the indices at every $r$ equal $u_p v_r$
and $z_p v_r$, respectively, with $u_p\ge0$ and $z_p$ real.
A term $b$ uses the index $br$. These assertions hold simultaneously
for all indices and good primes.
\end{itemize}

Let $F_h(g,\xi)$ be the packet of \secnum{sec:packets} formed from
the enlarged level vector of \secnum{sec:level}. Its squared norm
is the projected trace density. The vectors used to form the Gram
measures against Haar measure times $\mathrm{d}\xi$ are
\[
                  P_r F_h(rg,\xi),\qquad r\in\Delta .
\]
The unitary factor is essential in off-diagonal entries. Covariance
holds before taking limits by $P_{rd}=P_dP_r$, since the common
factor $P_d$ preserves inner products. The right packet integral
commutes with the left operators, giving the even equations at each
index. Local sections give convergence of the diagonals on compact
tests to the translated counting lifts.
Cauchy--Schwarz gives local bounds on every entry from those on the
diagonal. A diagonal extraction on countably many compact tests and
indices gives simultaneous limits, also for the eigenvalues, which
are bounded at each fixed prime by degree times weight. The diagonal
limits are $\nu_r$. Positivity on rational complex linear combinations
gives absolute continuity of all entries against $\theta$ and positive
semidefinite densities almost everywhere. The Hilbert space is the
completion of the formal span modulo its null space. Change of variables
gives covariance. The squared norm of each equation residual is zero
as a measure by convergence of its finite Gram expansion. This
construction requires no pointwise convergence of eigenfunctions.

\subsection*{Shared labels}
A Borel label $F$ on $X$ or on the product is \emph{shared} if, for
every $r,s\in\Delta$, $F(\Gamma rg)=F(\Gamma sg)$ almost everywhere
where both corresponding diagonal densities are positive.
Equivalently the two labels agree on the common part of the counting
lifts to every Hecke cover from $\Delta$. The common part is where
both densities relative to their sum are positive. Indeed the cover
for $d\in\Delta$ has group $\Gamma\cap d^{-1}\Gamma d$ and maps
$[g]\mapsto\Gamma g,\Gamma dg$ with identity on the auxiliary variable.
The intersection has finite index on each side by clearing rational
denominators when conjugating a sufficiently deep principal subgroup.
Taking $d=sr^{-1}$ and using local sections gives the comparison.

\begin{lemma}\label{lem:shared}
The lifted equations persist under conditioning on a shared label.
They also persist under any fixed right translation in $G$.
\end{lemma}
\begin{proof}
Enumerating the indices, we assign to $g$ the label of the first
positive index, which need not be the identity. This is measurable
and independent of the enumeration almost everywhere by sharing.
Covariance makes the resulting map $\Delta$-invariant almost everywhere.
We disintegrate all Gram measures over this map with respect to the
law of $F$ downstairs. For the diagonals
the conditionals are exactly the translated counting lifts of the
conditional probabilities by uniqueness. Absolute continuity on the
label space with respect to this law follows for the diagonals by
countably many local sheets and for the remaining entries by positivity.
One can work on compact pieces with finite measures, using the weighted
sum of diagonals for a common reference and its densities for every
entry. All linear measure identities and positivity on the countable
tests persist, including change of variables since the map is invariant.
Taking densities again proves the first assertion. Right translation
commutes with the entire left action, proving the second. The same
disintegration of two lifts against their sum and its two densities
shows that shared labels remain shared upon conditioning on another
shared label.
\end{proof}

Since $\xi$ itself is shared, Lemma~\ref{lem:shared} gives the lifted
equations on $X$ for almost every projected conditional law of
\secnum{sec:flows}, also after the fixed rotation for that $\xi$.
The other shared labels will be the square class (\secnum{sec:split}),
the expanding leaf measure (\secnum{sec:leaves}) and the stabilizer
algebra of an ergodic component (\secnum{sec:labels}).

\subsection*{Transport on the sheets}
Hilbert space calculations on these vectors use the usual counting
adjoints. A section at $g$ is a measurable vector in the completed
formal span, with coordinate measurability in the orthonormal basis
obtained by Gram--Schmidt from the enumerated generators, skipping
zero residuals. By covariance the map
$v_r(dg)\mapsto v_{rd}(g)/\sqrt{J_d(g)}$ extends to an isometry
onto the fiber at $g$. The pullback $L_d$ is this transport followed
by multiplication by $\sqrt{J_d(g)}$. Thus
\[
 L_d v_r=v_{rd},\qquad L_e L_d=L_{de},\qquad
 \int_B\|L_d w(g)\|^2\dd\theta(g)=\int_{dB}\|w(g)\|^2\dd\theta(g)
\]
for every measurable $B$, by the chain rule and reindexing.
On a quotient we integrate equivariant sections over a measurable
fundamental set. The basic section $v_1$ has norm one on $X$.

The last identity verifies the change of sheets in the branch norm
lemma of \secnum{sec:modes}. Indeed, summing over the target sheets
of the kernel-line cover gives $(p+1)p^{d_1}$ copies of the input
integral before normalization. The dilation has $p^{d_0}$ sheets
also with the kernel line marked. On the normal core the same identity
makes each fractional translation unitary for normalized sheet count.
Thus both the contraction and the projection argument apply to these
sections. The factor $\sqrt{J_d}$ accounts for the change of measure
even when the translated probabilities are singular.

Splitting into local sheets also shows that finite sums transpose by
reversing branches with unchanged weights, including on restrictions
to Borel sets. By Cauchy--Schwarz the squared operator norm is bounded
by the product of the absolute row and column sum bounds.

\subsection*{Rational marks}
Suppose a fixed real line or Lagrangian $W$ has $gW$ rational at almost
every frame. We can likewise take a fixed real endomorphism $D_0$ up
to sign for which $gD_0g^{-1}$ is rational up to sign. On the space
of rational marks we give the section its full value at that mark and
zero elsewhere. The sum of squared norms on this cover remains one.
More explicitly, for the countable mark set $\mathcal M$ we use the
quotient of $G\times\mathcal M$ by the simultaneous left action of
$\Gamma$, with counting measure on the second variable. A branch
$b$ at $(g,M)$ takes its value from $(bg,bM)$ using the transport
above, independently of the left representative in the sum.
The $T^2,Z$ equations hold with the mark transported by the same rational
map, using conjugation for endomorphisms. Indeed at $g$ every nonzero
index $r$ carries exactly $rgW$ or $rgD_0g^{-1}r^{-1}$. By countability
this holds simultaneously, including when the base index has zero
vector. Thus the equation with transported mark is the original
equation or zero on both sides. For subspaces the representatives in
$P$ of \secnum{sec:parabolic} keep the reference mark $E$ fixed.
These arguments apply after the conditionings of Lemma~\ref{lem:shared}.

\begin{proposition}\label{prop:subspace}
A probability with the lifted equations admits no fixed real line or
Lagrangian $W$ such that $gW$ is rational almost surely.
\end{proposition}
\begin{proof}
Let $F$ be the section on the full marked space. The transported
operators are bounded and self-adjoint by their finite row and column
degrees. Hence the one-prime splitting giving \eqref{eq:evenrec}
applies even if its signed summands leave the graph of the mark.
For each good prime,
$Q_\infty$ commutes with $B$ since it projects to the unitary part
of $U$. On that part $B$ is a unitary shift of $\log D$ by $\log p$.
It has no eigenvector, since the squared masses of such a vector
on disjoint translates of $1\le D<p$ would all be equal. Indeed gap
cutoffs commute with the $Q_j$, and $U,B$ move them exactly.
A nonzero vector killed by the polynomial \eqref{eq:evenrec} on
this summand would generate a nonzero finite dimensional invariant
space containing an eigenvector. Thus $Q_\infty F=0$.

By \secnum{sec:modes}, $u_p+|s_p|\le C$ uniformly. Some band
$a\le D\le b$ with $0<a<b<\infty$ has positive mass. For $i\ge 1$
the norm of $B^i F$ on it is at most the norm of $F$ on
$a/p^i\le D\le b/p^i$ by the cutoff identity in \secnum{sec:tails}
and contraction. This tends to zero as $p$ increases, by finiteness
and $D>0$. The coefficients in \eqref{eq:evenrec} stay bounded
and $c_0=1$, contradicting the positive band mass.
\end{proof}

\section{Local paths and an even choice of operators}\label{sec:paths}

We next need a quantitative bound on the mass of a small flag
neighborhood. The local calculation that proves the multiplication
lemma of \secnum{sec:even} also supplies the operators for this bound.

We use integers localized at $p$ or their completion $\mathbb{Z}_p$, the
compatible residues modulo all powers of $p$. A unit is exactly an
element nonzero modulo $p$, by successive inversion. The lattice counts
below are finite counts modulo prime powers. Distinct primes combine
independently by the Chinese remainder theorem.

A lattice between $p^n$ times the original and the original, self-dual
for the form divided by $p^n$, has elementary exponents in decreasing
order
\[
 n/2+a,\quad n/2+b,\quad n/2-b,\quad n/2-a,\qquad a\ge b\ge 0 .
\]
A symplectic basis realizes these in order $e_1,e_2,f_2,f_1$.
Indeed, let $u$ be the minimum valuation of a lattice vector. Its
primitive factor extends to a symplectic basis. By self-duality the
lattice contains $p^{n-u}$ times the whole module, and its opposite
coordinate is divisible by $p^{n-u}$. Splitting off this pair reduces
the assertion to dimension two. We denote the sum of weight
$p^{-2a-b}$ by $C(a,b)$, dropping scalar powers. Thus
\[
 T=C(1/2,1/2),\qquad Z=C(1,0),\qquad W_j=C(j/2,j/2),\qquad W_0=I .
\]
The lattices of the balanced operator $W_j$ correspond to free
Lagrangian direct summands modulo $p^j$. These counts also apply
to chains, since each intermediate rescaled lattice has its own
integral symplectic basis and the next step is specified by the same
local inclusions.

\subsection*{Multiplication by a simple step}
At a terminal vertex of type $(a,b)$ the reverse $T$ steps have the
following types before dominant reordering, with the indicated counts.
\[
\begin{array}{c|cccc}
 & (a-\tfrac12,b-\tfrac12)&(a-\tfrac12,b+\tfrac12)&
   (a+\tfrac12,b-\tfrac12)&(a+\tfrac12,b+\tfrac12)\\ \hline
 \text{pivot pair}&12&13&24&34\\
 \text{count}&1&p&p^2&p^3
\end{array}
\]
Dominant reordering sorts the absolute values in decreasing order,
with counts added when the results coincide. For the proof we enlarge
the terminal lattice by $1/p$ times lifts of a Lagrangian in its
reduction. We read the pivots starting with the last coordinate in
the basis just chosen. Pair $12$
has no parameters. Pair $13$ allows adding $e_2$ to $f_2$ with a free
coefficient. Pair $24$ allows adding a multiple of $e_1$ to $e_2$ and
of $f_2$ to $f_1$ with coefficients constrained by pairing, and a free
$e_1$ addition to $f_1$. Pair $34$ is the symmetric graph cell. A
pivot divided by $p$ has exponent at most that of every earlier
addition divided by $p$. Thus the triangular change in the terminal
basis conjugates to an integral unitriangular change in the ambient
basis. The two pivot exponents decrease by one and $n$ decreases by one.

This counts the product with final step $T$. Reversing both steps
gives the other product with identical coefficients because each shape
is self-adjoint by paired exponents. Thus $TC(c,d')$ is supported
on the distinct dominant neighbors of $(c,d')$, each with normalized
coefficient $1+O(1/p)$. Indeed at $(a,b)$ multiply the count by
$p^{2a+b-3/2-2c-d'}$. Before reordering the four exponents cancel
exactly. Reordering can only increase $2c+d'$, and the already ordered
nonnegative shift for each neighbor contributes the leading term,
including on walls. Signed permutations make the neighbor relation
symmetric. Iteration bounds the coefficient of a single endpoint of
type $(a,b)$ in $T^k$ by $C_k p^{-2a-b}$ for fixed $k$. Every balanced
$j$ step occurs in $T^j$ with at least its own weight by successive
balanced shifts. Counts here use fixed initial and terminal frames
with the scalar identifications.

In particular,
\begin{equation}
 \begin{aligned}
 T^2&=W_2+(1+p^{-1})Z+d p^{-3}I,\\
 Z^2&=C(2,0)+(1+p^{-1})W_2+(p-1)p^{-2}Z+pd\,p^{-4}I.
 \end{aligned}
 \tag{8.1}\label{eq:squares}
\end{equation}
For the second identity we use the index-$p$ intersection neighbors in
\secnum{sec:even}. Multiplication of indices bounds a two-step
intersection index by $p^2$. For index $p^2$ the intermediate contains
the common intersection and is contained in the sum. Indeed the triple
intersection already has index at most $p^2$ in the initial lattice,
and the two hyperplanes in the intermediate span it. If they coincided
the endpoint intersection would have index at most $p$. Modulo the
common intersection the endpoints are perfectly paired by the form
modulo integers. An intermediate chooses a subgroup of order $p$ in
the terminal quotient and its annihilator in the initial quotient.
There is one choice for the cyclic quotient and $p+1$ for the elementary
one. For an index-$p$ endpoint the line in the initial reduction
must agree for both neighbors, since distinct lines force their
intersection inside the initial lattice with index $p^2$ there.
The $p-1$ other lifts of the same line all work. This proves
\eqref{eq:squares}.

By simultaneous reduction as in \secnum{sec:even}, these local normal
forms classify the global left classes up to the right integral action.
The identities therefore hold for the pullbacks, including transported
marks. In particular $T$ commutes with $Z$, completing the proof
of the local multiplication lemma.

Every shape $(a,b)$ occurs in $T^{2a}$ with normalized coefficient at
least one. Indeed, the path with positive first-coordinate half-steps
and $a+b$ positive followed by $a-b$ negative second-coordinate
half-steps stays dominant. The reverse rule gives the bound at each
step. Consequently a
bounded positive combination of shapes with integral $a$ and
$2a\le6$ is bounded coefficientwise by a constant times a sum of even
powers of $T$.

\subsection*{Three even operators}

We abbreviate $C(i/2,j/2)$ to $C_{ij}$ for single digits $i,j$.
For the flag estimate each shape must have $b\ge1$, since the
centralizer count below costs $p^{2a}$ against the weight $p^{-2a-b}$.
We shall use
\begin{equation}
                    W_2,\qquad W_4,\qquad T C_{53}.
 \tag{8.2}\label{eq:alternative}
\end{equation}
The third operator is a positive sum of $C_{42},C_{44},C_{62},C_{64}$.
The need for a third choice can already be seen with unitary spin
parameters. At $t^2=s=1$ the eigenvalues of $W_2,W_4$ both tend to
zero as $p$ tends to infinity. For $t=1$ the spin polynomial is
$(1+X^5)/(1+X)$, so all four roots have modulus one. At this point
the eigenvalue of $TC_{53}$ tends to one. The operator $Z$ by itself
has $b=0$.

We claim that all three operators in \eqref{eq:alternative} act by
scalars under the lifted equations and that for every sufficiently
large good $p$ at least one scalar has absolute value $\ge c_0$ for
an absolute $c_0>0$. With $t$ a formal variable for $T$ we put
$z=s-1-p^{-2}$. Expanding the products in the second row and
subtracting known terms gives the shapes in the first row successively.
\[
 \begin{array}{c|cccccccc}
  \text{shape}   &W_2&C_{31}&W_3&C_{40}&C_{42}&W_4&C_{51}&C_{53}\\
  \text{product} &T^2&TZ&TW_2&Z^2&TC_{31}&TW_3&TC_{40}&TC_{42}
 \end{array}
\]
The reverse rule and \eqref{eq:squares} give unit coefficient for
the new shape and bounded polynomial coefficients in $1/p$ for all
others. The parity in $t$ agrees with the first subscript modulo two.
Thus the operators in \eqref{eq:alternative} are polynomials in
$T^2,Z$ and one may evaluate them at $t^2=u$.

Write $\omega_j$ and $c_{ij}$ for the polynomials of $W_j$ and
$C_{ij}$. Exactly $\omega_2=t^2-(1+1/p)s$. The limiting relations
as $1/p\to0$, with $z=s-1$, are
\[
 \begin{aligned}
 c_{31}&=tz-t,                    &\omega_3&=t\omega_2-c_{31}-t,\\
 c_{40}&=z^2-\omega_2-1,         &c_{42}&=t c_{31}-c_{40}-\omega_2-z,\\
 \omega_4&=t\omega_3-c_{42}-\omega_2,&c_{51}&=t c_{40}-c_{31},\\
 c_{53}&=t c_{42}-c_{51}-\omega_3-c_{31}.
 \end{aligned}
\]
In particular the limiting polynomial of $\omega_4$ is
\[
                  t^4-3st^2+s^2+2t^2-1 .
\]
Its weighted degree is at most four for every $p$, with weights one
for $t$ and two for $s$. Suppose all three scalars tend to zero along
primes tending to infinity and set $t=\sqrt u$. If $t$ is unbounded,
we pass to a subsequence tending to infinity. Then $s/t^2\to1$ by
$\omega_2$, so $\omega_4/t^4\to-1$, a contradiction. Otherwise $s$
is bounded as well. Passing to limits gives $s=t^2$ and
$0=-(t^2-1)^2$. At $t^2=s=1$ we have $c_{31}=-t$, $\omega_3=0$,
$c_{40}=-1$, $c_{42}=c_{51}=0$ and $tc_{53}=1$. This proves the claim.

\subsection*{Weighted returns}

For a probability with the lifted equations we select one such
operator at each of $n_0$ primes. For a Borel set $E$ let $R(E)$ bound,
at each $x\in E$, the total product weight of paths
\[
 x\longrightarrow y\longleftarrow x',\qquad x'\in E,
\]
using any two selected sums, with repetitions allowed. Then
\begin{equation}
 \nu(E)\le R(E)/(c_0 n_0)^2 .
 \tag{8.3}\label{eq:returns}
\end{equation}
We apply the sum of operators with signs matching their eigenvalues
to the basic section cut to $E$. Its inner product with the full
section has magnitude at least $c_0 n_0\nu(E)$. Its squared norm is
at most $R(E)\nu(E)$ by expansion, bounding each inner product by
half the sum of squared norms and reversing paths. The same holds
on marked spaces with transported marks, without a density assumption
after conditioning.

\subsection{A centralizer count for infinitesimally symplectic marks}\label{sec:centralizer}

\begin{lemma}\label{lem:centralizer}
Let $D_0$ be a rational infinitesimally symplectic matrix with
$\tr(D_0^2)\ne 0$, represented integrally after clearing denominators.
Outside primes dividing a nonzero integer of size at most
$C(1+\|D_0\|)^C$ for the integral representative, the number of
$D_0$-stable sublattices of multiplier $p^n$ and shape $(a,b)$ is
at most $C_n p^{2a}$. For $W_j$ the bound is $C_j p^j$.
\end{lemma}
\begin{proof}
We replace $D_0$ by its semisimple part $D_1$, a rational polynomial
in $D_0$. For the square-free part $f$ of the characteristic
polynomial we start at $D_0$ and iterate
$X\mapsto X-f(X)f'(X)^{-1}$ in the algebra modulo the characteristic
polynomial. The divisibility of the error by the radical doubles at
each iteration, so two steps suffice in degree four. On generalized
eigenspaces this gives the same eigenvalues without nilpotent parts.
The result is infinitesimally symplectic since generalized eigenspaces
pair only for opposite eigenvalues, by moving powers across the pairing.
Only boundedly many rational operations in bounded dimension are
used, including the greatest common divisor and inversion by linear
systems. We exclude the primes dividing the denominators, the discriminant of the
square-free polynomial, the nonzero constant term after deleting any
zero factor, and $2$. The product has the required polynomial bound.
At the remaining primes distinct roots are separated by units over an
unramified splitting extension. Spectral projections there are integral
by interpolation. The polynomial giving $D_1$ has integral local
coefficients, so it suffices to count $D_1$-stable lattices.

For detail on the local algebra, factor the separable reduction over
the finite field. Coprime monic factors lift uniquely one digit at
a time by the B\'ezout identity with correction degrees less than those
of the corresponding factors. The linear correction map is bijective
modulo $p$. Each lifted irreducible factor gives a free ring over
$\mathbb{Z}_p$ with residue a field. Every nonzero element is a power of $p$
times a unit by reducing coefficients and lifting inverses, so ideals
are powers of $p$. Coprime factors over the ground ring give
complementary integral idempotents. Stable lattices split under them,
and the alternating form pairs factors for opposite roots. Thus the
idempotents need not be self-adjoint. For further splitting adjoin
roots by the same procedure. Choosing an entry of least valuation
and clearing its row and column repeatedly reduces submodules of
free modules to elementary divisors. These show that a ground lattice
is determined by its extension, by contraction back to the ground
module.

Each simple nonzero factor has module rank one over its lifted ring.
A generator modulo $p$ lifts to a generator by the unit determinant
test on the corresponding ground-ring basis. Only boundedly many powers of $p$ are possible.
If zero occurs, its eigenspace is a symplectic plane. A plane
sublattice with exponents $u\le v$ has at most $2p^{v-u}$ choices.
After removing $p^u$ we count primitive lines modulo $p^k$, $k=v-u$.
For $k>0$ their number is
\[
 \frac{p^{2k}-p^{2k-2}}{p^k-p^{k-1}},
\]
and for $k=0$ the lattice is unique. Here $v-u\le 2a$.

The remaining possibility has two repeated nonzero roots $\pm r$.
When split, either rank-two summand determines the opposite by duality,
giving the same bound. Otherwise the ring is quadratic with involution
$r\mapsto-r$, and the lattice is a rank-two module over it. Its
exponents $u\le v$ satisfy $u+v=n$ by duality. After removing $p^u$,
for $k=v-u>0$ one must choose a free isotropic line modulo $p^k$ for a
nonsingular Hermitian pairing. Indeed we represent the alternating
$\mathbb{Z}_p$-valued pairing with all scalar multiples of its first argument
by the ring trace pairing, perfect by the unit discriminant. Moving a
scalar across conjugates it. Multiplication by the unit $r$ makes the
resulting skew Hermitian pairing Hermitian. On a submodule divisibility
of the original form by $p^k$ is equivalent to that of the Hermitian
form.

There are $O(p)$ lines at the first digit. In an affine chart the
equation is a nonzero polynomial of degree at most two in two ground
coordinates. The norm term, trace-linear term and constant cannot all
vanish. Elementary one-variable counting gives at most $2p$ zeros,
with at most one more point at infinity. At an isotropic line the
derivative in a chart maps onto the ground field because a partner
pairs nontrivially and the trace is onto. Each further digit thus has
$p$ choices. This proves the required $O(p^k)$ bound. The four-simple-root
case includes quartic fields, both CM and totally real, and products
of fields, with no splitting condition or further uniformity assumption
on units or discriminants. Repeated and zero roots account for
reducible returns.
\end{proof}

\subsection{A flag bound on a recurrent segment}\label{sec:flags}

Let $H_*$ be either diagonal in \eqref{eq:walls}, with either sign
or a Weyl permutation, and put $a_t=\exp(tH_*)$. The top eigenspace
$E_*$ of $H_*$ is a line or a Lagrangian. We measure distance between
these flags by the norm of the difference of orthogonal projections.

\begin{proposition}\label{prop:flags}
In a relatively compact Borel set of lifts, consider the frames with
$gE_*$ within $\varepsilon$ of $g_0 E_*$, with $g_0,g_0^{-1}$ bounded.
Suppose for a large integer $n$ that
\begin{equation}
 \varepsilon\le C\exp(-n),\qquad
 \ell(\Gamma g_0 a_{n/4})\ge \exp(-\beta n).
 \tag{8.4}\label{eq:center}
\end{equation}
For absolute sufficiently small $\beta>0$, every probability with
the lifted equations assigns this set mass at most $C'\exp(-\alpha n)$
for an absolute $\alpha>0$. The minimum condition is needed only
at the center.
\end{proposition}

The center may be sampled from a different probability.
Under an $a_t$-invariant law with integrable $\log^+(1/\ell)$,
the probabilities of failure of the minimum bound in \eqref{eq:center}
are summable over $n$, by stationarity and the tail integral formula.
Hence almost every center satisfies it eventually by Borel--Cantelli.
The probability in Proposition~\ref{prop:flags} may be nonstationary. A fixed
right change of coordinates is allowed, since lift bounds and the
minimum along the conjugated segment change by fixed factors.

\begin{proof}
Let $P=\exp(\gamma n)$ with $\gamma>0$ small. Before imposing any
further restriction on the primes or choosing the auxiliary integer,
we list all integral return matrices $R$ from the indicated set to
itself using two steps from all shapes in \eqref{eq:alternative} at
primes $p,q\le P$. Each step has multiplier exponent $2$, $4$ or $6$.
For exponents $i,j$ we restore the scalar to give multiplier $p^i q^j$
and use $\Gamma$ on the terminal side to reach the chosen lift.
Thus $\|R\|\le CP^6$. In
the $g_0$ frame the blocks mapping the top space out of itself are
$O(P^6\varepsilon)$, since $R$ sends one nearby flag exactly to
another. In the line case the block from the middle to the bottom
has the same bound by applying the argument to $R^\sharp$ in the
reverse direction and taking the symplectic transpose.

The $(i',j')$ block of
\[
 a_{n/4}^{-1}g_0^{-1}R g_0 a_{n/4}
\]
acquires the factor $\exp((h_{j'}-h_{i'})n/4)$, with $h_i$ the
corresponding weights of $H_*$. For $h_{j'}>h_{i'}$ this multiplies
the errors by at most $\exp(n/2)$.
The other off-weight blocks gain at least $\exp(-n/4)$ without
using the flag error. Thus all off-weight blocks are bounded by
$CP^6\exp(-n/4)$. There is a reduced representative
$g'=\gamma_0 g_0 a_{n/4}$ with
$\|g'\|+\|(g')^{-1}\|\le C\exp(C\beta n)$ by \secnum{sec:marks}.
The integral conjugates $R'=\gamma_0 R\gamma_0^{-1}$ have entries
bounded by $C\exp(C(\gamma+\beta)n)$ and satisfy
\[
 \|[R',g'H_*(g')^{-1}]\|\le C\exp(-n/4+C(\gamma+\beta)n).
\]

We construct a single integral $D_0$ in the original coordinates
commuting with every $R$, with $\tr(D_0^2)\ne0$ and
$\|D_0\|\le C\exp(Cn)$. We consider the homogeneous integer system in the
ten symplectic Lie coordinates imposing commutation with every $R'$.
A maximal independent set of rows gives a system with pivot columns
forming a nonsingular minor. Its determinant has
absolute value at least one, so correcting the pivot coordinates of
$g'H_*(g')^{-1}$ costs at most $C\exp(-n/4+C'(\gamma+\beta)n)$ by
cofactors, independently of the number of rows. For $\beta,\gamma$ sufficiently small
this error times $1+\|g'H_*(g')^{-1}\|$ tends to zero.
The corrected real vector still has nonzero trace of its square.
Clearing the pivot determinant gives integral nullspace basis vectors
of size at most $C\exp(C'(\gamma+\beta)n)$. By polynomial interpolation
some combination with coefficients $0,1,2$ has nonzero trace of its
square. Conjugating back by $\gamma_0,\gamma_0^{-1}$ of size at most
$C\exp(Cn)$ gives $D_0$. No rational independence of any column
is required.

Among $\sqrt P\le p\le P$ the excluded integer of
Lemma~\ref{lem:centralizer} removes $O(1)$ primes, since its logarithm
is $O(n)$. After also excluding $\Sigma$, we select operators by
\eqref{eq:alternative} at the remaining $n_0\gg P/\log P$ primes.
For distinct primes the terminal lattice $R^\sharp\mathbb{Z}^4$ is
stable under $D_0$ by commutation. For given shapes $(a,b),(a',b')$
there are at most $Cp^{2a}q^{2a'}$ terminal lattices, with one
intermediate per terminal by coprime primary decomposition.
Lattices determine terminal frames since bases for the same divided
form differ by $\Gamma$. Multiplication by the weights leaves at most
\[
                  Cp^{-b}q^{-b'}\le C/P
\]
per ordered pair after the bounded sum over shapes. For equal primes
the chains are dominated by a bounded sum of powers $T^j$ with
$j\le12$. Each terminal shape has at most $Cp^{2a}$ stable lattices
of individual weight at most $Cp^{-2a-b}$. There are boundedly many
shapes, including the scalar return. Common scalar powers cause no
change at fixed total multiplier. Hence \eqref{eq:returns} bounds
the mass by $C(1/n_0+1/P)$, as required.
\end{proof}

The proof used an infinitesimally symplectic matrix commuting with
every return. A self-adjoint endomorphism presents a different
obstruction, since its stable lattices can be much more numerous.

\section{Excluding the symplectic splitting}\label{sec:split}

\begin{proposition}\label{prop:split}
Suppose $D_0$ is a fixed traceless real endomorphism with nonzero
scalar square, either infinitesimally symplectic or symplectically
self-adjoint. For a probability with the lifted equations,
$gD_0g^{-1}$ cannot be proportional to a nonzero rational matrix
almost surely.
\end{proposition}

We call such a proportionality a projective rational mark. Multiplication
of a rational representative by a rational scalar makes its square
$dI$ for a signed square-free integer $d$. The label $d$ is countable
and shared, since conjugation by a normalized rational similitude
acts rationally. By Lemma~\ref{lem:shared} we may condition on $d$
and rescale the fixed $D_0$ over
$\mathbb{R}$ so that $D_0^2=dI$. We now have a rational mark up to sign
as in \secnum{sec:lifts}. Write $D$ for its rational matrix in the
current basis.

Suppose first that $D_0$ is infinitesimally symplectic. A set of
marked frames of positive mass has bounded least denominators.
For primes $p$ larger than the bound and prime to $2d$, the marks
at both ends of a return using such primes are integral at $p$.
Transport of the mark therefore makes the terminal lattice stable
under the starting matrix. The repeated-root calculation in
Lemma~\ref{lem:centralizer} applies uniformly at these primes because
the polynomial is $X^2-d$. As in
\secnum{sec:flags}, \eqref{eq:returns} with arbitrarily many large
primes forces the mass to vanish, a contradiction.

For a self-adjoint mark there are already $(p+1)^2$ or $p^2+1$
stable planes at level zero, as we shall see. With the weight
$p^{-3/2}$ their contribution is of order $\sqrt p$. To circumvent
this loss we follow two successive steps that raise the denominator
and test the $T^2$ equation against the resulting vector.

\subsection{Neighbors of a self-adjoint endomorphism}\label{sec:neighbors}

Suppose $D_0^\sharp=D_0$. For a good prime $p\nmid2d$ the level $k$
is the least nonnegative integer with $p^k D$ integral locally.
It is independent of sign and of the integral symplectic basis.
We work up to scalar on a local lattice $L$, using its unimodular
alternating form after division by the multiplier. A $T$ neighbor
is the inverse image of a Lagrangian in $L/pL$. This describes
reverse edges as well. The two inclusions show that the level
changes by at most one. With $\one_k$ the level-$k$ projection put
\[
 A_k^{\mathrm{hor}}=\one_k T\one_k,\qquad B_k=\one_{k+1}T\one_k,\qquad
 Z_{i,j}=\one_i Z\one_j .
\]
Here $A_k^{\mathrm{hor}}$ preserves the level, and we omit the comma
for single digits in $Z_{i,j}$. The operator $B_k$ maps functions on level $k$ to functions on
level $k+1$ by evaluation at lower neighbors. The test vector will
be $B_1B_0f_0$ for the level-zero part $f_0$ of a restricted section.
We shall need both its norm and the action of the horizontal block
at level two. With $\epsilon=1$ if $d$ is a square modulo $p$ and
$\epsilon=-1$ otherwise, the relevant identities and estimates are
\begin{equation}
 \begin{aligned}
 B_0^*B_0&=\beta I,\qquad \beta=1-\epsilon p^{-2},\\
 B_k^*B_k&=I\quad(k\ge1),\qquad \|A_k^{\mathrm{hor}}\|\le C\sqrt p\quad(k\ge0),\\
 A_{k+1}^{\mathrm{hor}}B_k&=Z_{k+1,k}\quad(k\ge0),\\
 B_0^*Z_{10}&=\alpha A_0^{\mathrm{hor}},\qquad \alpha=1-\epsilon p^{-1},\\
 \|Z_{k,k}\|&\le C,\qquad \|Z_{k+1,k}\|\le C\sqrt p,\\
 Z_{i,j}&=0\quad (|i-j|>1).
 \end{aligned}
 \tag{9.1}\label{eq:blocks}
\end{equation}
The identities concern transported sums with their full multiplicities.
We may restrict denominators away from $p$ throughout, since both
directions of every edge act by conjugation integral and invertible
there.

At level zero the two eigenspaces over a splitting field are mutually
perpendicular symplectic planes, by self-adjointness, trace zero
and $D^2=dI$. In the split reduction the stable Lagrangians number
$(p+1)^2$, one line in each plane. In the nonsplit reduction they
number $p^2+1$, the lines over the quadratic field, all isotropic
since $\langle v,Dv\rangle=0$. In the split case a Lagrangian
containing an eigenline is stable. Indeed the component of its
second vector in the same symplectic eigenplane must lie in that
line, by orthogonality. Subtracting it gives a vector in the other
plane. Hence every line
in an unstable plane belongs to a unique stable plane, the span of
$v,Dv$ for a generator $v$. This holds also in the nonsplit case.
Exactly $p+1$ stable planes therefore meet an unstable plane in a line.

At $k>0$ put $D'=p^kD$. Its reduction is nonzero and square zero.
Its rank is even since the form matrix times $D'$ is skew-symmetric.
Thus its image equals its kernel, a Lagrangian $L_0$ of dimension two.
A neighbor can go down only at $L_0$, since its lattice $M$ must
satisfy $D'M\subset pM$. This candidate does go down. Its lattice
is $D'L+pL$, and $(D')^2L\subset p^2L$. To stay at level at most
$k$ a plane must be stable under the reduction. A transverse plane
is impossible. Every plane meeting $L_0$ in a line is stable. For a
second vector $v$ outside the kernel its image lies in $L_0$ and
is perpendicular to $v$, so it lies in the intersection line.
There are $p(p+1)$ such planes by counting the other $p$ planes
through each line of $L_0$. All remaining $p^3$ go up.

The row and column sums give the bound for $A_k^{\mathrm{hor}}$. Every upper
vertex has a unique lower neighbor, so $B_k^*B_k$ is multiplication
by the upward degree divided by $p^3$, with no cross terms. At zero
the upward degree is $(p+1)(p^2+1)$ minus the stable count. This gives the first
two lines of \eqref{eq:blocks}.

\subsection{Comparing the two kinds of edges}\label{sec:edges}

Two distinct $T$ neighbors of one lattice are $Z$ neighbors of each
other precisely when their planes meet in a line, by the intersection
index $p$ with the same relative scaling. Such a $Z$ pair has $p+1$
common $T$ neighbors and a transverse pair has one, also by
\eqref{eq:squares}. A $Z$ jump of two levels would require $p+1$
lower neighbors at the upper end, contrary to uniqueness. For a
level-preserving $Z$ step, the line $pM\bmod pL$ of \secnum{sec:even}
must be stable under $p^kD\bmod p$. At positive level this gives
at most $p+1$ lines in the kernel. At zero there are at most
$2(p+1)$ eigenlines. The $p$ lifts per line and weight $p^{-2}$
give the bound for $Z_{k,k}$.

Fix $y$ of level $k+1$ and let $u_0$ be its unique lower neighbor.
At $u_0$ we count the level-$k$ neighbors $x$ whose planes meet the
plane for $y$ in a line. There are $p+1$. For $k=0$ this was proved
for unstable planes. For $k>0$ the $y$ plane is transverse to the
kernel plane. Each line of the $y$ plane has a unique perpendicular
line in the kernel plane by perfect pairing. Together the two lines
span the required neighbor.

Each such $x$ is a $Z$ neighbor of $y$. Among their $p+1$ common
$T$ neighbors only $u_0$ has level $k$. The others have level $k+1$
since $y$ has just one lower neighbor and $x$ has level $k$. Distinct
$x$ use disjoint sets of these $p$ neighbors by uniqueness of lower
neighbors. This exhausts the $p(p+1)$ same-level neighbors of $y$
and all paths through them to level $k$. Another lower $Z$ neighbor
would require $p+1$ common neighbors of which at most one could be
$u_0$, so there is none. Thus each lower $Z$ edge occurs with weight
$p\cdot p^{-3}=p^{-2}$ in $A_{k+1}^{\mathrm{hor}}B_k$. This gives the identity
and the off-diagonal norm bound.

For $B_0^*Z_{10}$ a path starts at level-zero $u_0$, goes to an unstable plane
$y$ and returns by $Z$ to $x$. For a given stable plane $x$ in the
split case each of its $p-1$ noneigenlines lies in $p$ other planes,
all unstable. In the nonsplit case this holds for all $p+1$ lines.
The multiplicity is $p(p-\epsilon)$, giving $\alpha$ after division
by $p^2$. These counts are at a fixed lifted frame. Changes of
integral basis at intermediate frames produce the same terminal
pullback by \secnum{sec:lifts}. This proves \eqref{eq:blocks}.
The $(2,0)$ block of $TZ=ZT$ now gives
\begin{equation}
           A_2^{\mathrm{hor}}B_1B_0=Z_{21}B_0=B_1Z_{10}.
 \tag{9.2}\label{eq:commuteblocks}
\end{equation}

\subsection{The cost of a rational splitting}\label{sec:cost}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:split}]
Let $M$ be large enough that the set of all marks of least denominator
at most $M$ has mass $m_0>0$. For each $p>M$ as above we restrict
the basic marked section to the set where the denominator with its
$p$-part removed is at most $M$. Denote the resulting section by
$f$ and put $f_k=\one_k f$. The restriction commutes with
$T,Z$, so $T^2 f=u_p f$, $Zf=z_p f$, $\|f\|\le1$ and
$\|f_0\|^2=m_0$. The positive-level sets supporting these restrictions
are disjoint for distinct $p$, since each denominator in them has
just one prime divisor larger than $M$. Thus we can choose good
primes tending to infinity for which
\begin{equation}
                   \sqrt p\,\|f-f_0\|\longrightarrow0 .
 \tag{9.3}\label{eq:small}
\end{equation}
Otherwise the sum of the positive-level squared norms would diverge
by $\sum_p1/p=\infty$. Indeed the products of $(1-1/p)^{-1}$ over
initial sets of primes dominate the partial harmonic sums, and
$-\log(1-1/p)\le 2/p$.

The zero block of $Zf=z_p f$ gives $|z_p|=O(1)$ by \eqref{eq:blocks}.
The first block gives $\|Z_{10}f_0\|=o(1)$ since the other terms
cost at most $C\sqrt p\,\|f-f_0\|$. Hence $\|A_0^{\mathrm{hor}}f_0\|=o(1)$ by
$B_0^*Z_{10}=\alpha A_0^{\mathrm{hor}}$. Put $g=Tf$. The tridiagonal estimates
and \eqref{eq:small} give, in norm,
\[
 g_0=o(1),\qquad g_1=B_0 f_0+o(1),\qquad g_2,g_3=o(1),\qquad
 \|g\|=O(1).
\]
Consequently $u_p=\|g\|^2/\|f\|^2=O(1)$. The second level of
$Tg=u_p f$ reads
\[
                 B_1g_1+A_2^{\mathrm{hor}}g_2+B_2^*g_3=u_p f_2 .
\]
We pair this identity with $v=B_1B_0f_0$. By \eqref{eq:blocks}
the first term contributes $\|v\|^2+o(1)=\beta m_0+o(1)$. For the middle term the bound
$\|A_2^{\mathrm{hor}}\|\ll\sqrt p$ alone would not suffice. Self-adjointness
and the $(2,0)$ block \eqref{eq:commuteblocks} give
\[
 \langle v,A_2^{\mathrm{hor}}g_2\rangle
 =\langle B_1 Z_{10}f_0,g_2\rangle=o(1).
\]
The other two pairings are $o(1)$ by \eqref{eq:blocks} and
\eqref{eq:small}. This contradicts $\beta m_0\to m_0>0$.
\end{proof}

\section{Entropy after conditioning on an expanding leaf measure}\label{sec:entropy}

Let $\nu$ have the lifted equations, finite integral of $\log^+(1/\ell)$
and invariance under $a_t$ as in \secnum{sec:flags}. Put $T_0 x=x a_1$.
Let $U$ now denote the subgroup expanded in right coordinates, so
$\delta_t u=a_t^{-1}u a_t$ expands for $t>0$. This is the opposite
radical to the top flag. Up to fixed basis changes it is either
symmetric three-space of rate two or the Heisenberg group of
\secnum{sec:marks} with horizontal rate one and central rate two.

\begin{proposition}\label{prop:entropy}
Almost every component in the ergodic decomposition for the time flow
has a nonzero infinitesimal invariance in $U$. The assertion holds
also in reverse time.
\end{proposition}

The contradiction will concern entropy \emph{conditional on} the
expanding leaf measure $\Phi$. In the absence of translation
symmetries, $\Phi$ distinguishes points on a plaque. Predicting the
transverse coordinate to fixed accuracy will then give sublinear
conditional entropy for orbit names. On the other hand a name
containing a recurrent center lies in an exponentially small flag
ball. Proposition~\ref{prop:flags} gives a linear lower bound for
the same entropy, provided the Hecke equations survive conditioning
on $\Phi$. A lower bound for ordinary entropy would not suffice.

\subsection{Leaf coordinates and sharing}\label{sec:leaves}

There is a measurable map $\Phi$ to nonzero locally finite measures
on $U$ up to scale, with the identity in their support. It transforms
by $(\delta_t)_*$ under $a_t$, almost surely for each $t$. In small
product boxes $x=s(z)u$ its local restriction is the conditional
measure along $u$, centered by left multiplication by $u^{-1}$.
For points $x,xw$ of a common conull set on one local plaque,
\[
 \Phi(xw)=(L_{w^{-1}})_*\Phi(x)\quad\text{on all of }U,
 \qquad L_v(u)=vu .
\]
Moreover $\Phi$ is shared in the sense of \secnum{sec:lifts}.

For the construction we use countably many relatively compact boxes
from local sections of $G/U$ and small open coordinate balls, with
smaller interiors covering $X$. We include their integer time translates
with dilated coordinates and disintegrate the restrictions over $z$.
Almost every point lies in the support on its plaque. On an overlap
with one transition branch the transverse coordinates differ by a
local diffeomorphism and plaque coordinates by a left translation
depending on the transverse point. Restriction and normalization
of the two disintegrations give agreement up to scale by uniqueness.

More precisely, we use a countable family of transverse neighborhoods
with finite unions of rational coordinate balls whose closures lie
in such an overlap. A compact set in a connected common plaque domain
can be treated with one scalar by covering it and paths to the base
point by finitely many such balls, shrinking the transverse neighborhood
to keep the same branch. We disintegrate the entire union at once,
including a neighborhood of the base point. Thus gaps in the support
cannot introduce independent scalars on the separate balls. By exhaustion
the comparisons hold on every common centered ball on which the
charts follow the same group translation.

For almost every $x$, recurrence gives arbitrarily large $n$ with
$T_0^{-n}x$ in a fixed smaller box. Such an $x$ has no nonidentity period in $U$,
since a period would contract to a nonidentity period arbitrarily
near the identity in a fixed injective box. The translated boxes then contain
arbitrarily large centered balls on the plaque because inverse dilation
contracts compact sets. Once the open unit ball fits, normalization
on it gives compatible restrictions and hence $\Phi$ by exhaustion. Choosing
the first adequate box for each integer radius and using countably
many continuous tests gives measurability. The construction is unchanged
by adding countably many boxes. Adding translates by a fixed real
time proves covariance by invariance. For two points of the conull set on a common
local plaque the large boxes centered at the first contain the second
with arbitrarily large margin. Both then use the same plaque conditional,
giving the whole-group formula. The simultaneous assertions use only
countably many charts, with conull sets also of full conditional measure.

We shall use the fact that every bounded time-invariant function
is constant almost surely on almost every conditional plaque. Indeed,
in a box we couple two independent plaque samples over the same $z$,
integrating against the restricted transverse measure. Both marginals
are dominated by $\nu$. For a compactly supported continuous
approximation to the function the difference at the two points tends
to zero under negative integer time by contraction. Invariance bounds
the two integrated errors by twice the $L^1$ approximation error,
which can be made arbitrarily small. Countable tests give the same
assertion for invariant labels.

\begin{compatlemma}
On every finite Hecke cover the two endpoint measures $\Phi$ agree
up to scale almost everywhere on the common part of the counting
lifts. After normalization on the open unit ball, they agree there
as measures on all of $U$.
\end{compatlemma}
\begin{proof}
Let $\nu_1,\nu_2$ be the counting lifts and $\sigma=\nu_1+\nu_2$.
The three finite measures are time invariant. Both densities
$h_i=\mathrm{d}\nu_i/\mathrm{d}\sigma$ are time invariant, hence
constant on almost every conditional plaque for $\sigma$ by the
preceding argument. Where $h_i>0$, the plaque conditional for
$\nu_i$ thus agrees after normalization with that for $\sigma$.
In boxes projecting injectively under both maps, the former is the
pullback of the corresponding endpoint conditional, since each map
preserves right $U$ coordinates.

We use a countable cover by such boxes with smaller interiors and
include all integer translates. We discard a single $\sigma$-null set
for the comparisons, support and recurrence statements, imposing
the assertions for $\nu_i$ on $\{h_i>0\}$, where the two measure
classes agree. We also discard all integer translates of this null
set. At a remaining point with $h_1h_2>0$ both densities stay positive
at every integer return. For a fixed integer radius a sufficiently
late backward return to a smaller box brings the contracted ball
and the contracted unit ball inside one plaque. The finite-union
comparison above uses a single scalar for both. Dilation back to the
given radius and normalization on the unit ball give equality there.
Intersecting over integer radii and the countably many covers proves
sharing. Covariance at a real time is used for each fixed time, as
in the construction of $\Phi$.
\end{proof}

\subsection{Symmetries}\label{sec:symmetries}

Let $J(x)$ be the closed subgroup of left translations preserving
$\Phi(x)$ up to scale. It is measurable. We test proportionality by
cross products of integrals of pairs of compact tests, take a uniformly
convergent sum of bounded discrepancies and minimize on rational closed
balls using a dense subset. This detects intersection with those balls.
Closedness and continuity of the scalar follow by testing near each
group element with a nonnegative test having positive integral.

In exponential coordinates let $V=V(x)$ consist of directions whose
entire lines lie in $\log J(x)$. This is a Lie subalgebra by taking
powers of products with step $1/n$ for addition and using commutators
for brackets, since the group is at most two-step. It is measurable
by testing all rational multiples as above. The exponential of $V$
is a closed subgroup. Near the identity every element of $J$ belongs
to it. Otherwise write elements approaching the identity as
$\exp(v)\exp(w)$ with $v\in V$, $w\perp V$ by the inverse function
theorem. Then nonzero $w$ tend to zero with $\exp(w)\in J$.
Integer powers along a limiting unit direction give a new line,
a contradiction.

Covariance and recurrence make $V$ invariant under every $\delta_t$
almost surely. In fact under a real diagonal action with positive
eigenvalues a recurrent subspace is fixed. On its exterior line the
highest nonzero weight dominates all lower weights, so recurrence
allows only one weight. We use this observation for other subspaces
below. The infimum of a homogeneous radius on $J$ outside $\exp V$,
if nonempty, is positive finite and multiplied by a fixed factor
greater than one under $T_0$. We use the maximum of the horizontal norm
and the square root of the central magnitude in the Heisenberg case,
and Euclidean norm otherwise. This infimum is measurable by compact
tests with positive distance from $\exp V$. Stationarity rules out
a finite positive value, so $J=\exp V$ almost surely. The logarithm
of the scalar on $\exp V$ is a linear functional in exponential
coordinates by additivity along lines and the product limit. Under
dilation its norm tends to zero, hence it vanishes by stationarity.
Consequently $V$ is shared and time invariant. It is constant on
conditional plaques almost surely by \secnum{sec:leaves}, also in the
noncommutative case.

Conditioning on $V$ preserves time invariance and the lifted equations.
The resulting probabilities are invariant by the indicated fixed
subgroup. To see this, plaque conditionals are unchanged upon
disintegrating the transverse marginal by a label constant on plaques.
In centered coordinates at a typical point the measure is invariant
under left translations by $\exp V$. To obtain right invariance in the
original coordinate, observe that for almost every other point on the
plaque with displacement $w$, the translation formula on all of $U$
and constancy of $V$ imply $\Ad(w)V=V$. In the abelian case left and
right translations agree. In the Heisenberg case, if $V$ contains the
center, integrate first in the center. The conditional measure there
is Lebesgue up to a transverse factor by translation invariance, making
the central difference between left and right translations immaterial.
If $V$ misses the center, every normalizing $w$ centralizes $V$ since
the commutator is central and $V$ has zero intersection with the center.

Thus right invariance holds locally in all cases. Equivalently, the
integral of each right-action derivative of a compactly supported
plaque test vanishes. A partition of unity and integration along finite
flow segments give global invariance. The same argument applies on
further conditioning by invariant labels, including time-ergodic
decomposition, by plaque constancy in \secnum{sec:leaves}. Countable
dense $C^1$ tests suffice. We use no inheritance of the lifted equations
by those ergodic components. Section~\ref{sec:averages} gives the
ergodic decomposition.

\subsection{Incompatible conditional entropies for the zero subspace}\label{sec:zero}

Suppose that $V=0$ on a set of positive mass, and let $\nu_0$ be
the normalized restriction to this set. Since $V$ is shared and
time invariant, $\nu_0$ is stationary, has finite logarithmic moment
and retains the lifted equations. Plaque constancy leaves $\Phi$
unchanged. The translation formula and triviality of $J$ make $\Phi$
injective on each local plaque of the common conull set.

We construct a countable Borel partition $\cP$ of finite entropy
for $\nu_0$ with the following properties.
\begin{enumerate}
\item Each atom lies in a small product box of \secnum{sec:leaves}
with compact closure in that box. For $x,x'$ in an atom, the indicated
local lifts give a unique small displacement $x'=x\exp V_0$ of norm
at most a fixed small $\rho$ in logarithmic coordinates.
\item If a pair has the same names at consecutive times, the next
displacement is $\Ad(a_1^{-1})$ applied to the preceding displacement.
\end{enumerate}
On the band $j\le\log^+(1/\ell)<j+1$ we use boxes of diameter
at most $c\exp(-C(j+1))$ in uniform local group coordinates, with
$C$ large and $c$ small. By \secnum{sec:marks}
at most $C'\exp(C'(j+1))$ boxes are needed per band. A unit time
translation changes $\log\ell$ by a bounded amount. Thus the conjugated
displacement and the next one are within the injectivity radius at
the next point, proving the second property. We shrink the domains first
and disjointize in each band, including these countably many charts
in \secnum{sec:leaves}. Each pair in an atom can be represented in
the same small lift. The band index has finite mean and finite entropy
by comparing its probabilities with $2^{-j-1}$ using the log-sum
inequality. Conditional entropy in the band is bounded by the logarithm
of its number of atoms. This proves finiteness.

Let $\cP_0^n$ denote the names at times zero through $n$ inclusive,
and $H(\,\cdot\mid\Phi)$ mean Shannon entropy under the conditional
probabilities given $\Phi$. We claim
\begin{equation}
 H(\cP_0^n\mid\Phi)=o(n).
 \tag{10.1}\label{eq:sublinear}
\end{equation}
In an atom with box coordinates $(z,v)$, the pair $(\Phi,z)$ identifies
the point almost surely by injectivity along the leaf. Disintegration
on the current label, $\Phi$ and $z$ has singleton fibers in the
conull set. The next label therefore has conditional entropy zero
given these data.

For each $\eta>0$ there is a finite transverse label $Q$, given by
finite small grids in $z$ in finitely many atoms and constant on
the rest, such that
\[
 H(\text{next label}\mid\text{current label},\Phi,Q)<\eta .
\]
We choose nested grids with null boundaries for the corresponding
restricted transverse distributions and exhaust the atoms. Conditional
expectations on the increasing information converge in $L^2$ for
bounded tests by orthogonal projection onto increasing closed subspaces
with dense union in the limiting subspace. This proves the assertion
for finite truncations by continuity and then for all labels since
$\cP$ has finite entropy. Merging a tail of probabilities $p_i$ of
total mass $r$ into one label costs at most
$\sum_{\mathrm{tail}} -p_i\log p_i+r\log r$, which tends to zero.
The chain rule and decrease of conditional entropy upon adding
information follow by expansion of joint probabilities and concavity
of $-t\log t$.

Let $\cR_\varepsilon$ be a finite-entropy partition
refining $\cP$ with initial displacements of norm at most $\varepsilon$,
using the same band construction. Two points with this initial label
and common names through $j$ have displacements
\[
 V_j=\Ad(a_1^{-j})V_0 .
\]
Every component outside $\Lie(U)$ is $O(\varepsilon)$ because it is
neutral or contracting, and $\|V_j\|\le\rho$. In the finitely many
boxes used by $Q$ the two time-$j$ transverse coordinates therefore
differ by at most $C_Q\varepsilon$. Indeed $\exp V_j$ is
$O(\varepsilon)$ from the exponential of its $\Lie(U)$ part, which
moves inside one $U$ plaque in local coordinates. We may take the small boxes
inside translates of a fixed larger product chart at the identity
so the comparison of the two local lifts takes place in that larger
chart. The smooth transverse quotient map there is constant on local
right $U$ cosets. The bound uses the local displacements of the first
partition property and needs no uniform transverse estimate in
discarded atoms.

Thus $Q$ at time $j$ is predictable from $\cR_\varepsilon$ and the
prefix through $j$ with error tending to zero uniformly in $j$.
With one representative per nonempty prefix cell, an error requires a
point within $C_Q\varepsilon$ of a grid boundary in a selected atom,
a set of probability $o(1)$ by stationarity and the boundary choice.
Recording the error indicator bounds the conditional entropy by the
binary entropy of the error probability plus that probability times
the logarithm of the number of labels of $Q$. For sufficiently small $\varepsilon$
this is at most $\eta$.

Write $Z_j=\cP(T_0^j x)$, $Q_j=Q(T_0^j x)$ and let $\mathcal C_j$
consist of $\cR_\varepsilon,\Phi,Z_0,\ldots,Z_j$.
Since $\Phi(T_0^j x)$ is a function of $\Phi(x)$, the chain rule gives
\[
 \begin{aligned}
 H(Z_{j+1}\mid\mathcal C_j)
 &\le H(Q_j\mid\mathcal C_j)
       +H(Z_{j+1}\mid Z_j,\Phi(T_0^j x),Q_j)\le 2\eta,\\
 H(\cP_0^n\mid\Phi)&\le H(\cR_\varepsilon)+H(\cP)+2n\eta .
 \end{aligned}
\]
Dividing by $n$ and letting first $n\to\infty$ and then $\eta\to0$
proves \eqref{eq:sublinear} without an entropy assumption along
neutral leaves.

For the reverse inequality we use two laws. The stationary law
$\nu_0$ supplies a positive mass subset of one atom with bounded
lifts on which \eqref{eq:center} holds for every $n$ beyond a fixed
threshold, by \secnum{sec:flags}. By compatibility and
Lemma~\ref{lem:shared}, almost every conditional law of $\nu_0$
given $\Phi$ has the lifted equations. We apply the flag bound to
these laws, which need not be stationary.
In an $n$-name containing such a center the initial displacement
components in $\Lie(U)$ are $O(\exp(-n))$ by the second partition
property and the bound at final time. Deleting these components gives
an element of the Lie algebra of the flag stabilizer. Exponentiation
is Lipschitz on the fixed ball, so flag distance is $O(\exp(-n))$.
Proposition~\ref{prop:flags} bounds the conditional mass of the entire
name by $C\exp(-\alpha n)$, simultaneously for all such names.
Integrating minus the logarithm of conditional atom mass over the
chosen subset gives a positive linear lower bound, contradicting
\eqref{eq:sublinear}. Thus $V\ne0$ almost surely. Applying the same
argument with time reversed proves Proposition~\ref{prop:entropy}.

\section{Ergodic decompositions and three rigidity tools}\label{sec:tools}

Proposition~\ref{prop:entropy} gives invariance on individual
components. To use the arithmetic exclusions we must recover a
shared label. We compare the stabilizer algebras of the component
measures on the two sides of a finite cover.

For a probability $\eta$ on $X$ let $\frh(\eta)$ be the Lie algebra
of its stabilizer under the right action. It consists of $X_0\in\frg$
such that $\exp(tX_0)$ preserves $\eta$ for all $t$. It is closed
and is a Lie algebra by the product and commutator limits for matrix
exponentials. The stabilizer is closed by continuity. Near the identity
it consists of exponentials from $\frh(\eta)$ by the complementary
coordinate argument of \secnum{sec:symmetries}, using a local logarithm
and powers. The map $\eta\mapsto\frh(\eta)$ is measurable by the
compact tests there, now with countably many compactly supported
continuous tests and rational times.

\subsection{Averages}\label{sec:averages}

Through \secnum{sec:walls} the letter $N$ denotes a real averaging
subgroup. For vector groups, including split diagonal lines and planes
in logarithmic coordinates, $\delta_R$ denotes multiplication by $R$.
For the three-dimensional Heisenberg group we use coordinates
$(a,b,c)$ with cross term $ab'$ and dilation $(Ra,Rb,R^2c)$.
These follow from
\secnum{sec:marks} by changing the central coordinate by a quadratic
term and rescaling. Haar measure is Lebesgue by the product law.

Let $\eta$ be an $N$-invariant probability on $X$ or on any finite
Hecke cover. There is a conull set of $x$ on which
\begin{equation}
 \lim_{R\to\infty}\frac{1}{|Q|}\int_Q f(x\delta_R n)\dd n
       =\eta_x(f)
 \tag{11.1}\label{eq:averages}
\end{equation}
simultaneously for every bounded rectangular box $Q$ of positive
volume in these coordinates and every continuous $f$ vanishing at
infinity. Here $\eta_x$ is the ergodic conditional probability for
$N$. More generally one may replace $\one_Q/|Q|$ in the integral
by a bounded compactly supported Riemann integrable weight, multiplying
the right hand side by its integral.

\begin{proof}
In vector groups we use Euclidean balls and in the Heisenberg group
the symmetric balls
\[
 K_r=\{(a,b,c): |a|,|b|<r,\ |c-ab/2|<r^2\}.
\]
The product law gives $K_r K_s\subset K_{C(r+s)}$ and volume a
constant times $r^4$ in the latter case. For the weak $L^1$ estimate
on the centered maximal average on $N$, we cover a compact subset of
a level set by finitely many witnessing balls centered in that set.
At each step we select a remaining ball of largest radius and discard
all balls meeting it. Each discarded ball lies in a fixed enlargement of
its selected ball by the product law. The measure of the compact subset
is bounded by a constant times the sum of the disjoint volumes, at
most $C$ times the $L^1$ norm divided by the level. Inner regularity
gives the estimate.

For an action with invariant probability we truncate radii to $r\le L$
and apply this estimate to $n\mapsto f(xn)$ on $K_{C'L}$, extended
by zero, with centers in $K_L$. After integration in $x$ and division by
$|K_L|$, invariance gives the same bound up to a fixed constant,
uniformly as $L$ increases. For each fixed $Q$ in \eqref{eq:averages} the
absolute averages are bounded by a constant times this maximal
operator since $\delta_R Q\subset K_{C_Q R}$.

Averages converge almost surely on bounded invariant functions and
on bounded differences $f(xn_0)-f(x)$. The first assertion follows by Fubini
over $N$. For the second, rescaling gives
\[
 \frac{|\delta_R Q\,n_0\mathbin{\triangle}\delta_R Q|}{|\delta_R Q|}
       \longrightarrow 0 .
\]
The span of these tests is dense in $L^2$. Indeed a vector orthogonal
to the differences is invariant under every group element, as are
its bounded truncations. The maximal estimate and $L^1$ approximation
give almost sure convergence for bounded functions by bounding the
oscillation by twice the maximal error. By $L^2$ contraction and the
same dense span the limit is the orthogonal projection to invariant
functions, hence conditional expectation on the invariant sigma
algebra modulo null sets.

By separability of $L^2$, level sets of a countable dense collection
of invariant functions generate this sigma algebra modulo null sets.
The conditional probabilities $\eta_x$ are $N$-invariant by invariance
on it, using countably many translations and continuity. Countable
dense continuous tests and rational boxes give simultaneous convergence.
Volume approximation then gives all boxes, and uniform approximation
gives every continuous function vanishing at infinity. Almost every
conditional probability is ergodic. Indeed by disintegration the
averages of the countable tests converge almost everywhere in almost
every component to their component integrals. Contraction and density
in $L^2$ then leave only constants invariant there. This proves
\eqref{eq:averages}. Approximation by step functions in $L^1$ gives
the weighted assertion, since the error is bounded uniformly in $R$
by $\|f\|_\infty$ times the $L^1$ error. The proof applies unchanged
on each cover, with the same right action.
\end{proof}

\subsection{Stabilizer labels}\label{sec:labels}

Let $D$ be a connected positive diagonal group preserving $\nu$,
allowing conjugate coordinates. Let $\eta_x$ denote its ergodic
decomposition. We show that the $D$-invariant label $\frh(\eta_x)$
is shared. An arbitrary invariant label need not have this property.

On a finite cover the normalized counting lift of a $D$-ergodic
probability $\eta$ has finitely many ergodic pieces. An invariant set
has almost surely constant fiber cardinality by ergodicity, hence
probability a multiple of the reciprocal degree. This forces a finite
atomic invariant algebra. Every piece projects to $\eta$ by absolute
continuity and ergodicity. The algebra $\frh(\eta)$ is graded by the
$D$ weights, since it is stable under conjugation and interpolation
projects to eigenspaces. Its weight-zero flows commute with $D$ and
preserve the lift. By connectedness they permute the finite pieces
trivially, using strong continuity on $L^2$ by approximation by
compactly supported continuous functions. Nonzero weight flows also
preserve each piece. Indeed in the unitary representation an invariant
indicator is fixed by a flow contracted along a sequence in $D$,
by conjugating and using strong continuity. This contraction observation
works for every invariant vector. Projection gives the reverse
inclusion for the stabilizer algebra.

Disintegrating first into the lifts of $\eta$ therefore shows that
the averaging component on the cover has exactly the base Lie label
almost surely for each counting lift. On their common part the same
pointwise averages give the same component and the same label on the
two ends. This proves sharing. In particular conditioning on the
label retains the lifted equations, the moment bound and $D$ invariance.
By iterated disintegration on the $D$-invariant sigma algebra almost
every resulting probability is an integral of the original
$D$-ergodic components with this fixed $\frh$ and is invariant under
its flows.

We also need an observation about a single $D$-ergodic probability
$\eta$. Let $N$ be a vector or Heisenberg subgroup preserving it and
normalized by $D$. Then almost every $N$ component $\theta$ has
\[
 \frh(\theta)\subset\frh(\eta).
\]
Indeed $D$ permutes the $N$ components equivariantly by uniqueness,
as it preserves the $N$-invariant sigma algebra. The law of
$\frh(\theta)$ is invariant under conjugation by $D$. Subspace
recurrence as in \secnum{sec:symmetries} forces these subspaces
to be $D$-stable, using generators with positive real adjoint
eigenvalues. The resulting label is $D$-invariant and thus constant
by ergodicity. Its flows preserve the integral $\eta$. Equivariance
for each fixed element of $D$ and the invariant sigma algebra modulo
null sets suffice. The same reasoning allows passage from a wall
time to the full diagonal group when the latter already preserves
$\eta$.

\subsection{Recovering rational information from one orbit}\label{sec:rational}

Suppose a probability invariant under a connected group $N$ generated
by one-parameter unipotents is carried on $\Gamma gL$, for a closed
real matrix group $L$ containing $N$ and given in $G$ by polynomial
equations. For the groups used below, at almost every $\Gamma g'$
on that orbit there is a rational linear space $\frl$ of matrices
with
\begin{equation}
 \Ad(g')\Lie(N)\subset\frl\subset\Ad(g')\Lie(L).
 \tag{11.2}\label{eq:rational}
\end{equation}

We need only these inclusions. We work in the
orbit model $\Delta_0\backslash L'$, with $L'=gLg^{-1}$ and
$\Delta_0=\Gamma\cap L'$, where $b$ represents $\Gamma b g$.
The orbit and inverse parametrization are measurable by compact
exhaustion and local injective charts. In the space of polynomials in
matrix entries of degree at most $m$, let $I_m$ be the subspace
vanishing on $\Delta_0$. This subspace is rational by integer
evaluation and finite dimension, and preserved by left translation
of the argument by $\Delta_0$. Thus the subspace of polynomials
vanishing on $\Delta_0 b$ is a well-defined continuous function
on the orbit model and transforms by right translation of the
argument with inverse under the right action.

Along each conjugated one-parameter unipotent group the induced
linear action on polynomials is unipotent. Almost every subspace
is recurrent under time one, hence fixed by the entire flow. In
exterior coordinates its orbit is polynomial in time with highest
coefficient fixed. Recurrence forces the line of this coefficient to
be the original line, which is then fixed for all times. This holds simultaneously
for all $m$ and a countable generating family of flows, with
continuity giving the assertion for its closure. Translating back and evaluating
at the identity shows that the common zero set of $I_m$ contains
$b g N g^{-1}b^{-1}$ for every $m$. The common linearized equations
at the identity are rational and their solution space contains
$\Ad(bg)\Lie(N)$. They imply the linearizations of the defining
equations of $L'$, since those equations vanish on $\Delta_0$.

For the groups here these linearizations give exactly the Lie algebra.
Flag and block stabilizers, centralizers and normalizers of a matrix
Lie algebra preserve the indicated subspaces or tensors. For the
last group the linearized condition $[X_0,\frs]\subset\frs$
exponentiates by the exponential series. This proves \eqref{eq:rational}.

In particular, if $N$ preserves a unique line over $\mathbb{C}$ and $L$
preserves that line, the transported object is rational. The same
holds for a unique invariant Lagrangian. Indeed $\frl$ has the same
unique invariant object over $\mathbb{C}$. Its equations are rational, so
the object is fixed by every automorphism of $\mathbb{C}$ over $\mathbb{Q}$. To see
the field assertion, a nonrational algebraic element can be moved to
another root of its separable minimal polynomial. A transcendental
element can be included in a transcendence basis and shifted by one.
The algebraic embedding and a basis bijection extend to the algebraic
closures by successive adjunction of roots. A maximal such extension
is onto since its algebraically closed image contains the base and
the remaining extension is algebraic. Hence all ratios in a nonzero
Pl\"ucker chart are rational. Linear wedge equations recover the
subspace.

\subsection{Comparison of nearby generic points}\label{sec:shear}

We record two forms of a shearing argument. In both, a probability
$\theta$ is ergodic for a vector or Heisenberg group $N$. On a set
$E$ of arbitrarily large measure convergence in \eqref{eq:averages}
is uniform for each of the countably many rational boxes and dense
continuous tests. We discard sets of summably small measure for successive
tests by almost sure convergence, using rational radii by continuity.
Approximation gives uniformity for each fixed compactly supported
continuous test and bounded Riemann integrable weight of compact
support. If a Borel orbit $xL$ of a group containing $N$ has positive
mass, it has full mass by ergodicity. Otherwise in any positive measure
set one can take $x$ in the set and in the support of its restriction,
and points $x_j=xb_j$ there with $b_j\to I$ outside $L$.

\subsubsection*{Local comparison}
Suppose for such pairs in $E$ and $R_j\to\infty$ that on a small
open box about the identity
\[
 b_j\delta_{R_j}(n)=\delta_{R_j}(F_j(n))d_j(n),
\]
where $F_j$ converge smoothly to a local diffeomorphism $F$, with
smooth inverse convergence on inner neighborhoods, and $d_j$ converge
uniformly to a continuous $d$. Then $\theta$ is invariant by every
$d(n)$ on that box. Indeed we average a compactly supported continuous
test on the two descriptions of $x_j\delta_{R_j}n$ over any small
subbox $Q$. On the right we subdivide to freeze $d$ at nearly constant
values, with uniformly small error by continuity of translations in
the uniform norm. The integration densities pushed by $F_j$ converge
in $L^1$ to those pushed by $F$, by uniform Jacobian and inverse
convergence and zero volume of image boundaries. We apply
\eqref{eq:averages} with these limiting weights at $x$. Refinement
and uniformity at $x_j$ give
\[
 \theta(f)=\frac{1}{|Q|}\int_Q\theta(f(\,\cdot\,d(n)))\dd n .
\]
Shrinking $Q$ to a point proves the assertion by continuity. This proof also works for two varying
points in $E$. If the limiting discrepancy is the identity at zero,
nearby values lie in the local exponential of $\frh(\theta)$.

\subsubsection*{Semisimple comparison}
Let $S_0$ be a connected group preserving $\theta$, one of a split
$\SL_2$, a product of two split $\SL_2$'s, or $\SL_2(\mathbb{C})$ viewed as
real. Let $N$ be the full real upper unipotent group, the product
of the two such groups, or the complex upper group, respectively.
If $\theta$ is ergodic for $S_0$, it is ergodic for $N$. Indeed in a
continuous unitary representation a vector fixed by the real upper
group is fixed by the positive diagonal. With $u,l$ the upper and
lower elementary matrices, for $r>0$ we have
\[
 u((r-1)/\varepsilon)\,l(\varepsilon)\,
 u((r^{-1}-1)/\varepsilon)=
 \begin{pmatrix}r&0\\\varepsilon&r^{-1}\end{pmatrix}.
\]
The distance of the vector to its translate tends to zero as
$\varepsilon\to0$. Diagonal contraction gives the opposite group and
in the complex case both imaginary directions as well. Elimination
shows that these groups generate. Applying the argument to indicators
in each factor proves the ergodicity assertion.

Suppose there is a decomposition
\[
 \frg=\frs_0\oplus\frc\oplus\frm,\qquad
 \frs_0=\Lie(S_0),\quad \frc\ \text{the centralizer of }\frs_0,
\]
where $\frm$ is $S_0$-stable and has no $S_0$-fixed vectors. Suppose
$\frh(\theta)\subset\frs_0+\frc$. Then $\theta$ is carried on a
single orbit of the normalizer $L$ of $\frs_0$, provided
$\Lie(L)=\frs_0+\frc$. In the applications the latter equality follows
by bracketing the decomposition with $\frs_0$ and using the absence
of fixed vectors in $\frm$.

To prove this, suppose there is no such orbit. We adjust the nearby
points to get a transverse comparison. We take $E$ of sufficiently large measure
with uniform convergence for the finite family of upper and lower
groups obtained by conjugating $N$ by factor Weyl elements, including
the complex group as a whole. These groups are ergodic by the same
argument. For a small bounded open ball $B$ in $S_0$, Fubini and
invariance give a positive measure set of $x$ for which $xr$ belongs
to $E$ for more than $9/10$ of $r\in B$. There are $x,x_j$ in that set
with
\[
 x_j=x s_j c_j\exp(V_j),\qquad s_j\in S_0,\quad
 c_j\in\exp\frc,\quad V_j\in\frm,
\]
all factors tending to the identity, $V_j\ne0$, by local product
coordinates outside $L$. For large $j$ we can find $r_j\in B$ with both
$xs_jr_j$ and $x_jr_j$ in $E$ by overlap and continuity of translated
ball volume. Their discrepancy is $c_j\exp(V'_j)$ with
$V'_j=\Ad(r_j^{-1})V_j\in\frm$, nonzero and tending to zero.

For a vector parameter $v$ of a group from our finite family,
\[
 P_j(v)=\Ad(n(v)^{-1})V'_j
\]
is polynomial of bounded degree with coefficients tending to zero
by unipotence. The fixed spaces on $\frm$ of the family have common
intersection zero by generation. Thus for one group and a subsequence
the polynomial is nonconstant. We choose $R_j$ so that the largest
norm of a nonconstant coefficient in $P_j(R_jv)$ is one. Then
$R_j\to\infty$ and a subsequence converges to a nonzero polynomial in
$\frm$ vanishing at zero. In the local comparison $F_j$ is the
identity and the discrepancy after the shift is
$c_j\exp(P_j(R_jv))$. The resulting invariance gives nonzero
arbitrarily small logarithms in $\frm$ belonging to $\frh(\theta)$,
a contradiction. This proves the orbit assertion.

\section{Two parabolic shears}\label{sec:parabolicshears}

We now fix a wall flow and condition on the shared stabilizer algebra
$\frh$ of its ergodic components, as in \secnum{sec:labels}. Suppose
$\frh$ contains no real conjugate of the full positive diagonal Lie
algebra. We exclude two configurations by the local comparison. All
real coordinate changes are fixed at this label. If $\eta$ is almost
any of the original time-ergodic components with this label, then for
each $N$ below almost every $N$-ergodic component $\theta$ of $\eta$
has $\frh(\theta)\subset\frh$ by \secnum{sec:labels}. We obtain
orbit information for $\theta$ and apply Proposition~\ref{prop:subspace}
to the law conditioned on $\frh$.

\subsection*{A full radical}
Suppose $\frh$ contains the Lie algebra of an entire maximal radical
$N$ and time is a nontrivial positive diagonal of the derived split
$\SL_2$ of its Levi. We use upper coordinates for $N$. If $\theta$ is
not carried on one orbit of the corresponding parabolic, the nearby
generic pairs of \secnum{sec:shear} can be chosen with discrepancy
outside the parabolic. We factor $b_j$
near the identity in upper radical, Levi, lower radical order by local
product coordinates. Let $\delta_R$ be conjugation by the center of
the Levi expanding the upper radical with weights one in $\Si$ and
one and two in $\Kl$. We choose $R_j$ so that inverse dilation on the
lower factor brings its largest absolute coordinate to one. Thus
$R_j\to\infty$ and $\delta_{R_j}^{-1}(b_j)$ tends on a subsequence to
a nonidentity lower radical element $L$. Near $n=I$ we factor
\[
 \bigl(\delta_{R_j}^{-1}(b_j)\bigr)n=F_j(n)M_j(n)V_j(n)
\]
in upper, Levi, lower order. The factorization is smooth near $L$
by the product map, translating on the right by $L^{-1}$. In the
open upper chart of the quotient by Levi times lower, the $F_j$
are left multiplication followed by taking coordinates. Thus they
and their limit are local diffeomorphisms with converging inverses.
Applying $\delta_{R_j}$ to the product makes the residual factor
tend to the Levi part $M(n)$ of $Ln$. By \secnum{sec:shear},
$\theta$ is invariant by $M(n)$ near the identity.

This gives a Levi element in $\frh$ with nonzero scalar differential.
In $\Si$, writing $Y$ for the lower symmetric block of $L$, the
bottom right block of $Ln(X)$ is $I+YX$. The top Levi determinant
is $\det(I+YX)^{-1}$ with differential $-\tr(YX)$, nonzero for
some $X$. In $\Kl$ the bottom right entry equals one plus the
pairing of the last row of $L$ minus the last standard row with
the last column increment $(u,v,0)^\tp$ of $n$. It is the inverse
of the first diagonal Levi entry and has nonzero differential.
Taking the weight-zero projection for time within the Levi leaves
a diagonal independent of time. This contradicts the hypothesis
on $\frh$.

Hence almost every $\theta$ is carried on a parabolic orbit.
In $\Kl$ the full radical fixes a unique line even over $\mathbb{C}$, since
the joint kernel of the infinitesimal action is the top line.
In $\Si$ it has a unique invariant Lagrangian. Indeed a Lagrangian
invariant by a transvection in direction $e$ contains $e$. If the
plane contains $v\notin e^\perp$, subtracting $v$ from its image
gives a nonzero multiple of $e$. Otherwise $e$ lies in the alternating orthogonal of
the plane, which is the plane itself. This applies to $e_1,e_2$.
By \eqref{eq:rational} the fixed reference line or plane thus becomes
rational at almost every frame of the conditional probability,
contradicting Proposition~\ref{prop:subspace}.

\subsection*{Two diagonal transvections}
In $\Si$ coordinates suppose $\frh$ contains the two upper symmetric
diagonal entries and time has top logarithms $(1,-1)$ up to common
scale. The preceding case excludes the full upper radical, so assume
it is missing. Let $N$ consist of the two diagonal entries. Again
suppose $\theta$ is not supported on one orbit of the full Siegel
parabolic. Omitting $j$, we write the discrepancy of a generic pair as
\[
 b=u(E)m(L)l(Y),\qquad m(L)=\diag(L,L^{-\tp}),
\]
where $u,l$ are the symmetric upper and lower groups. Put
$X=R\diag(v_1,v_2)$. Direct elimination gives the upper, Levi top
and lower coordinates of $bu(X)$ as
\[
 E+LX(I+YX)^{-1}L^\tp,\qquad L(I+XY)^{-1},\qquad (I+YX)^{-1}Y.
\]
Since $Y\ne0$, we can choose $R\to\infty$ making the maximum of
\[
 R|Y_{11}|,\quad R|Y_{22}|,\quad R|L_{12}|,\quad
 R|L_{21}|,\quad R^2|Y_{12}|
\]
equal to one. Passing to a subsequence gives the signed limits
$y_1,y_2,l_{12},l_{21},w$. For small $v$ put $q_i=v_i/(1+y_i v_i)$.
The diagonal part of the upper coordinate divided by $R$ tends
smoothly to $(q_1,q_2)$, a local diffeomorphism. Its undivided
off-diagonal entry tends by the two-by-two inverse formula to
\[
 l_{21}q_1+l_{12}q_2-wq_1q_2 .
\]
The Levi tends to the diagonal with top entries $(1+y_i v_i)^{-1}$
and the lower factor to $I$. Since the upper group is abelian, these
limits give precisely the comparison of \secnum{sec:shear}.

If either $y_i$ is nonzero, the residual derivative along that axis
gives an independent diagonal, possibly plus an off-diagonal upper
symmetric term. Conjugation by the off-diagonal upper flow removes
this term since its weight on that diagonal is the nonzero sum of
the top logarithms, and the flow commutes with time. Thus $\frh$
would contain a conjugate full diagonal. Otherwise the nonzero
off-diagonal polynomial supplies the missing upper group. Both
conclusions are impossible. We again obtain support on parabolic
orbits. The two transvections have a unique invariant Lagrangian,
which must be rational after transport by \eqref{eq:rational},
contradicting Proposition~\ref{prop:subspace}.

\section{Full diagonal invariance}\label{sec:full}

\begin{proposition}\label{prop:full}
A probability with the lifted equations, finite logarithmic moment
and invariance by $A_0$ or any real conjugate of $A_0$ is Haar.
\end{proposition}
\begin{proof}
A fixed right translation preserves the hypotheses with the conjugated
group, since shortest lengths change by bounded factors. We may
therefore work with $A_0$. We apply Proposition~\ref{prop:entropy}
to every Weyl conjugate of the two walls in both signs. For almost
every $A_0$-ergodic component $\eta$, the algebra $\frh(\eta)$ meets
each corresponding expanding Lie algebra nontrivially. Indeed we
apply the proposition on the original probability and disintegrate
the wall-ergodic
decomposition over the $A_0$-invariant sigma algebra. Within almost
every $A_0$ component the wall-component stabilizers are contained
in $\frh(\eta)$ by \secnum{sec:labels}, with the wall time as
normalized subgroup. Equivalently subspace recurrence makes the wall
labels invariant by the full diagonal almost surely.

The roots on top logarithms $(x_1,x_2)$ are
\[
 \pm 2x_1,\quad \pm 2x_2,\quad \pm(x_1+x_2),\quad \pm(x_1-x_2).
\]
In the Lie matrices
$\left(\begin{smallmatrix}A&B\\ C&-A^\tp\end{smallmatrix}\right)$
with $B,C$ symmetric, diagonal entries of $B,C$ give the long roots,
off-diagonal entries of $B,C$ give the sums, and off-diagonal entries
of $A$ give the differences. Interpolation expresses $\frh(\eta)$
as the diagonal plus some root spaces. Its roots take both signs
on every wall by the preceding paragraph. They take both signs on
every nonzero vector since signs are constant on open chambers and
a strict sign on a boundary ray persists inside.

Here is the closure argument. The roots of $\frh$ are closed under
addition when the sum is a root, by the matrix bracket. Up to signed
permutations the required brackets are those of $2x_1,-x_1+x_2$
and of $x_1+x_2,x_1-x_2$, giving a symmetric off-diagonal and twice
a diagonal entry, respectively. If a short root occurs, a signed
permutation carries it to $x_1+x_2$. Negativity at $(1,1)$ requires its negative or a
negative long root. In the latter case, say $-2x_1$, addition gives
$-x_1+x_2$. Negativity at $(0,1)$ then requires $-2x_2$ or a short
root with negative second coordinate. Adding to existing roots gives
$-x_1-x_2$ in each case, using $-2x_1$ for $x_1-x_2$. Thus the
opposite pair of sums occurs. Both signs on $(1,-1)$ now force all
remaining roots. On either side any one of the three roots of that
sign gives the other two by adding or subtracting $x_1+x_2$. Without
short roots both signs on each coordinate force all four long roots.
Thus the algebra is full or exactly the two symplectic blocks.

In the block case we condition on the shared $A_0$-component label
$\frh$ as in \secnum{sec:labels}. Each such $\eta$ is ergodic under
the product $S_0$ of the two split $\SL_2$'s since it is already
ergodic under $A_0$. The complement of the block algebra consists
of cross maps, determined by one two-by-two map and its symplectic
adjoint. It is stable and has no fixed vectors by the independent
diagonal actions. The Lie centralizer is zero. The semisimple
comparison in \secnum{sec:shear} puts $\eta$ on a normalizer orbit.
By \eqref{eq:rational} with $S_0$ generated by unipotents, the
transported block algebra is rational. Its traceless self-adjoint
commutant is one-dimensional, generated by the difference $D_0$
of the projections, by commuting with both copies independently.
Solving the rational commutant equations gives a fixed projective
rational mark for the conditional probability, contradicting
Proposition~\ref{prop:split}.

Thus almost every component has full stabilizer. Such a probability
is Haar by local uniqueness of Haar measure and connectedness of $G$.
Indeed in polar decomposition the positive symplectic part is connected
to the identity by powers, and the unitary part by diagonalizing
a unitary matrix.
\end{proof}

\section{The two singular walls}\label{sec:walls}

\begin{wallprop}
Let $\nu$ be a probability on $X$ with the lifted equations and
$\int_X\log^+(1/\ell)\dd\nu<\infty$. If $\nu$ is invariant under
either of the flows generated by $H_K,H_S$ in \eqref{eq:walls},
then $\nu=m$.
\end{wallprop}

We condition on the shared Lie algebra $\frh$ of the ergodic
components for the given flow (\secnum{sec:labels}). By
Proposition~\ref{prop:entropy} in both time directions, almost every
such algebra has nonzero positive and negative weight spaces.
If $\frh$ contains a conjugate of the full split diagonal algebra,
Proposition~\ref{prop:full} gives the assertion for the conditional
probability. It remains to exclude the other possibilities.

In both cases below we fix the label $\frh$. The two shears of
\secnum{sec:parabolicshears} apply under the remaining hypothesis.
In the semisimple comparison of \secnum{sec:shear}, $\eta$ denotes
an original time-ergodic component with this label. Any subgroup
preserving $\eta$ and containing the flow acts ergodically on it.

\subsection{Klingen time}\label{sec:klingentime}

Write $\mathbb{R}^4=W\oplus V$ for the moving and fixed symplectic planes.
Cross maps in the symplectic algebra form $W\otimes V$, with $w\otimes v$
denoting the infinitesimal map
\[
 \xi\longmapsto \langle w,\xi\rangle v+\langle v,\xi\rangle w.
\]
Let $e,f$ denote the two moving directions. Their transvections have
weights $\pm 2$ and their cross maps have weights $\pm1$. Writing
$S(a,b)\xi=\langle a,\xi\rangle b+\langle b,\xi\rangle a$, composition
separately on $W$ and $V$ gives
\[
 [w\otimes v,w'\otimes v']
   =\langle v,v'\rangle S(w,w')+\langle w,w'\rangle S(v,v').
\]

If opposite cross directions have nonzero pairing in $V$, the bracket
has a nonzero split diagonal component on $V$ in the paired basis,
independent of time. If the pairing vanishes, the two $V$ directions
coincide. Their bracket gives the transvection in that $V$ line.
The three directions form the full Klingen radical for this fixed
line in $V$, with time the derived Levi diagonal, excluded by
\secnum{sec:parabolicshears}. If a cross direction occurs with just
an opposite transvection, bracketing supplies the opposite cross
direction with the same $V$ vector. Thus only the case of both
moving transvections with no cross directions remains.

Here $\frh$ contains $\frs_0=\spi(W)$ and lies in
$\frs_0+\spi(V)$. This is the semisimple comparison of
\secnum{sec:shear} with centralizer $\spi(V)$, since $W\otimes V$
has no $\spi(W)$-fixed vectors. The normalizer preserves $W,V$,
as $V$ is the fixed space. Thus \eqref{eq:rational} supplies a rational
space between the transported moving algebra and the transported
two-block algebra. For every such space the traceless symplectically
self-adjoint commutant is precisely the line of the difference of
the projections. Commuting with $\spi(W)$ already kills cross maps,
and a self-adjoint endomorphism on a symplectic plane is scalar.
This gives the contradiction of Proposition~\ref{prop:split} on the
fixed-label probability.

\subsection{Siegel time}\label{sec:siegeltime}

Let $B,C$ be nonzero upper and lower symmetric directions in $\frh$.
Their bracket has top block $BC$. If both have rank one and their
defining vectors pair nontrivially under the coordinate dot product,
$BC$ is rank one of nonzero trace. Its diagonalization gives the
second split direction. For zero pairing a change of plane basis gives
upper $11$ and lower $22$. We then interchange the second coordinate
with its symplectic partner with a sign. This gives the two diagonal
transvections of \secnum{sec:parabolicshears}.

Suppose one direction is invertible, say $B$ by time reversal. If
$C$ has rank one, we write it as a scalar times $vv^\tp$. When
$v^\tp Bv\ne 0$ the same diagonalization applies. Otherwise bracketing
$BC$ with $B$ gives $2BCB$, a nonzero rank-one upper direction paired
to zero with $C$, again excluded.

This leaves invertible $B,C$. In this case $\frh$ contains the lower
direction $B^{-1}$. Indeed it contains $CBC$ by bracketing and
\[
 \det(BC)\,B^{-1}=\tr(BC)C-CBC
\]
by the two-dimensional inverse formula. Hence $\frh$ contains a
copy $\frs$ of $\sli_2$ with the time diagonal.

To analyze the remaining directions we identify the four-space
with $W\otimes V$, where $W$ is the standard symplectic plane of
this copy and $V$ a two-space with nondegenerate symmetric form $Q$.
We send $e\otimes v$ to the upper vector $v$ and
$f\otimes v$ to the lower vector $B^{-1}v$. Then $Q$ has matrix
$B^{-1}$ and the alternating form is the product of the alternating
and symmetric forms. Taking adjoints in the factors gives
\[
 \frg=(\sli(W)\otimes I)\oplus(I\otimes\soi(Q))
             \oplus(\sli(W)\otimes\Sym_0(Q)),
\]
where $\Sym_0(Q)$ denotes trace-zero self-adjoint endomorphisms for
$Q$. The middle term is the centralizer. The part of $\frh$ in the
last term is $\sli(W)\otimes L$ for a subspace $L$ of the two-dimensional
$\Sym_0(Q)$. Indeed we extract the nonzero time weights and bracket with
opposite elements of $\frs$ to recover all three copies of their
coefficient spaces. Bracketing a remaining weight-zero element with
the raising element recovers its $\sli(W)$ coefficient, leaving only
the centralizer.

If $L\ne 0$, let $0\ne J\in L$. The trace-zero identity in dimension
two gives $J^2=qI$. For $q>0$ real diagonalization gives a
second split direction, since the eigenspaces are $Q$-orthogonal and
nondegenerate. For $q=0$ the raising and lowering tensors with
coefficient $J$ give, in the original blocks,
symmetric rank-one matrices with product zero, already excluded.
If $L$ is two-dimensional it contains a positive-square element,
by diagonalizing $Q$ and taking $\diag(1,-1)$. Thus the only remaining
nonzero case is a line with $q<0$.

In the negative case we rescale $J$ to have square $-I$. Then
\[
 \frh=\sli(W)\otimes\Span(I,J).
\]
Indeed a nonzero element of $\soi(Q)$ cannot preserve the line of
$J$ by commutator. The trace of $J^2$ forces the scalar of such a
commutator to vanish, and the commutant of $J$ is $\Span(I,J)$,
which is self-adjoint. This $\frh$ is the real Lie algebra of
$\SL_2(\mathbb{C})$ acting on the complex two-space with complex structure
$I\otimes J$. The complex determinant-one group is generated by
upper and lower complex unipotents by elementary elimination, so it
preserves $\eta$. Its Lie centralizer in $G$ is zero by the same
calculation.

The complement of $\frh$ consisting of symplectic Lie algebra maps
anticommuting with $I\otimes J$ is stable and has no fixed vectors.
Indeed conjugation by $I\otimes J$ preserves the symplectic Lie
algebra since that map is an anti-similitude. The commuting part
is exactly $\frh$. The semisimple comparison of \secnum{sec:shear}
and \eqref{eq:rational} therefore make the transported $\frh$
rational. Its traceless
self-adjoint commutant is the line of $I\otimes J$. Commuting with
$\frs$ forces an operator on $V$ and commuting with $J$ then forces
$\Span(I,J)$. Proposition~\ref{prop:split} applies with negative square.

Finally, if $L=0$, $\frh$ lies between $\frs$ and $\frs$ plus its
centralizer. The last summand in the decomposition has no
$\frs$-fixed vectors. We apply the semisimple comparison of
\secnum{sec:shear} to $\frs$, followed by \eqref{eq:rational}.
Every rational space obtained there has
infinitesimally symplectic commutant precisely the transported
one-dimensional $\soi(Q)$, which commutes with itself and with
$\frs$. Diagonalizing $Q$ shows that a generator has nonzero scalar
square. This is the skew case of Proposition~\ref{prop:split}.

This exhausts both wall cases. The real coordinates, and hence
the reference subspace or endomorphism, depend only on $\frh$.
Rationality after transport thus holds almost surely for the law
conditioned on $\frh$. It is to this law that we apply the arithmetic
exclusions. The remaining conditional probabilities are Haar by
Proposition~\ref{prop:full}, and integration proves the assertion.

\section{The finite cover and the compact representation}\label{sec:return}

\subsection{Haar probability on every sheet}\label{sec:sheets}

Consider a convergent packet subsequence. For almost every momentum,
the conditional trace law rotated to the ordered diagonal projects
to a probability on $X$ with the lifted equations, finite logarithmic
moment and invariance under at least one flow in \eqref{eq:walls}
(Sections~\ref{sec:packets}--\ref{sec:lifts}). The proposition of
\secnum{sec:walls} identifies this projection with $m$. It remains
to determine the relative masses of the sheets.

Every probability on $X_H$ projecting to $m$ is dominated by
$[\Gamma:H]m_H$. Indeed on each finite fiber it is bounded by counting
measure. Thus the rotated conditional probability has a bounded
density upstairs invariant by the indicated time.

Haar probability on $X_H$ is ergodic for either time. In the right
unitary representation on $L^2(m_H)$, translations are strongly
continuous by compact continuous approximation. If a vector is time
invariant and a root group contracts in either time direction, the
norm of its difference from a translate equals the difference norm
for the contracting conjugates, hence vanishes. For Klingen time
this gives all roots except $\pm2x_2$. Bracketing the short roots
$-x_1+x_2$ and $x_1+x_2$ gives $2x_2$, and their negatives give the
opposite. For Siegel time it gives all roots except $\pm(x_1-x_2)$.
Bracketing $2x_1$ with $-x_1-x_2$ and taking opposites recovers
these roots as in
\secnum{sec:full}. Opposite long roots give the diagonal.
By the product and commutator limits the stabilizer of the vector has
the whole Lie algebra, hence equals $G$ by connectedness.
A $G$-invariant $L^2$ function is constant almost everywhere, as is
seen by convolving on the right with a smooth compactly supported
probability kernel to obtain a smooth representative fixed by the
transitive action.

Consequently the rotated conditional trace probability is $m_H$,
and so is the original one. Each conditional matrix entry has bounded
density relative to this probability and is invariant entrywise by
\secnum{sec:flows}. The same argument makes those densities constant
in $g$. We have therefore obtained
\[
             \dd\rho(g,\xi)=\dd m_H(g)\,M(\xi)\dd\omega(\xi),
             \qquad M(\xi)\ge0,\quad\tr M(\xi)=1 .
\]
This argument uses the finite degree of the cover. It requires neither
normality of $H$ nor a choice of basis in an old space.

\subsection{Polarization and branching at the walls}\label{sec:branch}

By packet covariance,
$M(k\xi k^{-1})=\tau(k)M(\xi)\tau(k)^*$ almost everywhere for each
$k\in K$. Thus
\[
          l\longmapsto\tau(l)^*M(l\Lambda l^{-1})\tau(l)
\]
is invariant almost everywhere under each left translation of $K$.
Fubini makes it a single matrix $B$ almost everywhere. Right
translations by elements of $K_0$ give commutation with $\tau(K_0)$,
proving \eqref{eq:polarization}. Integrating over $\xi$ averages
$\tau(l)B\tau(l)^*$ to $I_V/d_\tau$ by irreducibility and trace one.
The marginal comparison in \secnum{sec:packets} gives
\eqref{eq:spatial} along the subsequence. Tightness gives such a
further subsequence from every subsequence. Thus the full sequence
converges, including against bounded continuous tests by compact
exhaustion.

The possible commutants in \eqref{eq:polarization} follow from the
stabilizer of the ordered diagonal. Identify $K$ with $\mathrm{U}(2)$
by the complex structure of the two symplectic planes. In the model
$\Sym^m\otimes\det^b$ the restrictions are as follows.
\begin{itemize}
\item At a regular momentum the positive real eigenlines determine
their negative partners. The stabilizer consists of independent
signs, with characters $(m-i+b,i+b)$ reduced modulo two, possibly
repeated.
\item On the Klingen wall the kernel is a complex line. The group
is $\mathrm{O}(1)\times\mathrm{U}(1)$ with distinct characters
$(m-i+b\bmod 2,i+b)$.
\item On the Siegel wall the positive eigenspace is a real plane
and $\mathrm{O}(2)$ acts on it and on its partners in the same way.
In circular vectors $e_1\pm\ii e_2$ the rotation weights are
$m,m-2,\ldots,-m$. Reflection fixing the first axis exchanges
opposite weights and contributes $(-1)^b$. Each nonzero pair gives
an irreducible two-dimensional type since the distinct circle
characters are exchanged. If $m$ is even the remaining line has
reflection sign $(-1)^b$.
\end{itemize}
These formulas follow from the monomials of \secnum{sec:types}.
There can thus be nontrivial polarization blocks at one momentum.

\subsection*{Ordered frames at finite energy}

Even when two eigenspaces merge in the limit, projection and
orthogonalization give a measurable $k(\xi)\in K$ putting the
symmetric part of $\xi$ into the prescribed order. For a compactly
supported continuous frame test $a$ the ordered matrix measure
is defined by
\[
 \int_{X_H\times\frg}\int_{K_0}
   a(gk(\xi)l)\,\tau(k(\xi)l)^*\dd\rho_h(g,\xi)
                   \tau(k(\xi)l)\dd l ,
\]
where $\mathrm{d}l$ is Haar probability on the stabilizer of the
\emph{limiting} diagonal. Along any sequence of momenta approaching
a point of the limiting shell, every limit of the diagonalizers
diagonalizes that momentum in order. Any two limits differ on the
right by $K_0$. Thus the averaged test has a unique limit there by
compactness. To pass to weak limits we restrict to a compact set,
extend the continuous restriction from the shell, and use the
uniformly small error near its compact part and vanishing mass off
its neighborhoods. Tightness controls the discarded part.
Equation~\eqref{eq:polarization} and right Haar invariance now give
$B\dd m_H$ for the ordered measure and $m_H$ for its trace. This
also covers eigenspaces merging at either wall.

\subsection{Scalar vectors in an isotypic space}\label{sec:scalar}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:que}]
For a fixed scalar coordinate of an irreducible section, the
normalized conclusion follows from \eqref{eq:spatial} and
\eqref{eq:schur}. More generally let $\varphi$ be any normalized
smooth scalar cuspidal joint vector of the fixed right isotypic
type, allowing sums across copies with the same equations. We set
\[
                     f(g)(k)=\varphi(gk)
\]
with values in the finite-dimensional span of the matrix entries
of that $K$ representation, with its $L^2(K)$ norm. For a finite
isotypic sum the orbit maps have those coefficient functions after
application of a linear functional. For the Hilbert space closure,
Fubini and right invariance first give membership almost everywhere
and smoothness then gives it everywhere. The transformation law uses
the left regular representation on that coefficient space, a sum of
equal contragredient types by left multiplication on each column.
The compact Casimir is fixed. The differential and Hecke equations
hold there by commutation with right translations and the integrated
squared norm is one.

The argument through \secnum{sec:sheets} therefore gives, along a
convergent subsequence, a spatial matrix limit $C\dd m_H$ for a constant
positive matrix $C$. Let $L$ denote evaluation at the identity on the
finite-dimensional coefficient space. Since $Lf(g)=\varphi(g)$,
the scalar limit is $(LCL^*)\dd m_H$. Its mass is one by tightness
and normalization, so $LCL^*=1$. This retains all cross terms. When the absolute
value of a scalar function is not $K$-invariant, its base probability
is the pushforward, equivalently the right $K$ average. For sections
the squared norm descends directly. In all cases the surviving mass
and Haar proportion are $\lambda=c=1$.
\end{proof}

\appendix
\section{Obstructions and scope}\label{sec:appendix}

\subsection{The sign and the level action}

The dependence on the level enters the height threshold through
$\Sigma$ and the density bound through $[\Gamma:H]$. At $p\mid N$
the local vector is unrestricted. Growth of the weight would also
change the compact Casimir in \secnum{sec:energy}.

The exchange of two coordinates has square $I$ but carries the first
coordinate vector to the second. Similarly, an equation for $T^2$
does not assign a sign to $T$. In \secnum{sec:level} the two successive
bit flips implement $S_{pI}$, whose contribution cancels the scalar
action in $P_a$. Thus $P_{ca}=P_a$ for every allowed positive scalar
$c$, including on the extra coordinates used in the Gram matrices.

At $p\mid N$ the matrix $\diag(p,p,1,1)$ and its adjoint are both
nonzero modulo $p$, but their product vanishes. The residues $Nj$
also vanish, so neither the inverse label rule nor the corresponding
grid of translations would be available.

\subsection{Local parameters and vanishing amplifiers}

Write the spin factors as $1-rX$ with $r=x,x^{-1},y,y^{-1}$.
Putting $A=x+x^{-1}$ and $B=y+y^{-1}$ gives
$t=A+B$ and $s=2+AB$. Negating both $x,y$ leaves $u=t^2$ and $s$
unchanged. The local Saito--Kurokawa model $x=\sqrt p$, $|y|=1$
has
\[
                      |t|\ge\sqrt p+1/\sqrt p-2 .
\]
Any uniform bound $Cp^{1/2-\varepsilon}$ with $\varepsilon>0$
on all roots would exclude this model. In \eqref{eq:cutoff} large
parameters instead obstruct a large maximizing height. Conversely,
two reciprocal unit pairs can give $t=0$, for example
$(\ii,-\ii,\ii,-\ii)$. These local examples make no assertion of
global realization.

For $t=s=0$ the spin polynomial is $1+X^4$ and the signed choices
$T,W_2$ vanish together. The simultaneous limiting zero of $W_2,W_4$
in \secnum{sec:paths} occurs at different parameters, $t^2=s=1$.

\subsection{Counting short vectors and the constant mode}

In the lattice of lengths $h,h,1/h,1/h$ from \secnum{sec:marks},
the primitive vectors $h(e_1+j e_2)$ for
$1\le j\le\lfloor1/(2h)\rfloor$ have length below one for small $h$.
Their integrated count cannot be bounded by total probability.
Even a sequence putting only $\sqrt h$ mass there and the rest at
the identity has unbounded such moments. The tail estimates use
regions with unique marks.

On a radical-constant function the $p+1$ positive Levi branches
can add coherently. At full level the constant function has $T$
eigenvalue $(p+1)(p^2+1)/p^{3/2}$. The exclusion of $Q_\infty$
in \secnum{sec:modes} is thus essential.

\subsection{Noncommuting shifts and the cutoff direction}

In Klingen coordinates the horizontal shifts by $v/p$ and $w/p$
have commutator of central coordinate $2v^\tp Jw/p^2$. On the
central character of frequency $p$ this scalar is generally
nontrivial for odd primes. The shifts cannot be simultaneously
diagonalized there. Bounding all cross terms in absolute value
would discard the cancellation in the square of the finite sum
of twisted translations. Section~\ref{sec:modes} uses the exact
central characters.
At two primes the left reduction of horizontal coordinates changes
the central offset, as in \secnum{sec:parabolic}.

Output at $Rp^j$ under $B^i$ sees input at $Rp^{j-i}$. Reversing
the positive exponent in $w_{p,i}=|c_i|^2p^{+\sigma i}$ would leave
$p^{2\sigma(i-j)}$ after the multiplicity estimate. Nor is there a
constant bound on multiplicity. When $j=0$ and every coordinate of
$e'$ is at least $i$, all $n$ primes are candidates for reversing
the $i$-step.

\subsection{Reducible matrices and the rational splitting}

Let $E=\Span(e_1,e_2)$ at the identity frame. For any rank-one
symmetric $X$ modulo $p$ the integral matrix
\[
 pI+\begin{pmatrix}0&X\\0&0\end{pmatrix}
\]
has multiplier $p^2$, elementary divisors $1,p,p,p^2$, and fixes
$E$ pointwise after normalization. The $p^2-1$ left cosets are
distinct since the difference of the symmetric fractions is integral
only for equal residues. With entries of $X$ in $[0,p)$ the normalized
representatives stay in a common compact set. They also fix the
first line. Thus even at arbitrarily small flag radius there is no
uniform constant bound on the number of such matrices at all centers.
Section~\ref{sec:flags} uses recurrence at the center.

For the splitting into $\Span(e_i,f_i)$ the difference of projections
is traceless self-adjoint with square $I$. It stabilizes exactly
$(p+1)^2$ Lagrangians modulo an odd prime, obtained by choosing one
line in each plane. With $T$ weight $p^{-3/2}$ this gives order
$\sqrt p$. For the skew tensor $\diag(1,1,-1,-1)$ the count is only
$p+3$, from the two eigenplanes and $p+1$ complementary pairs of
lines under the duality. Treating the self-adjoint tensor as skew
would lose the required saving. Section~\ref{sec:split} uses the
equations at the first denominator levels and the divergent prime
harmonic sum.

Reducibility here concerns the return matrices. A restriction on
the automorphic representation would remove none of these branches
from the Hecke sum.

\subsection{Entropy and intermediate groups}

Positive ordinary entropy can be lost upon conditioning. The fair
binary shift has entropy $n\log 2$ in a block of $n$ symbols and
zero block entropy given the entire sequence. Likewise an invariant
label need not be shared. On two points with identity time and one
edge in each direction the constant vector has eigenvalue one for
the exchange, but neither point restriction does. Sections~\ref{sec:lifts},
\ref{sec:entropy} and~\ref{sec:tools} establish the common-part
condition before using conditional Hecke equations.

All four long root groups preserve the two symplectic blocks. Their
weights give both signs on every nonzero diagonal direction, so the
sign condition from wall entropy alone does not imply invariance
under the full group. At singular time an opposite pair can generate
just one $\SL_2$ containing the original diagonal. The additional
orbit and rationality conclusions from the shearing comparisons
are essential to the proof.

\subsection{Polarization at one momentum}

At a regular diagonal in $\Sym^2$, the first and last monomials
have equal sign characters. The rank-one projection onto their sum
commutes with both signs. On the Siegel wall the zero circle weight
is a separate line. Such matrices illustrate the covariance allowed
in \eqref{eq:polarization}, without asserting spectral realization.
The spatial average is scalar by \eqref{eq:schur}. A coordinate
can vanish at a single rotation even when the section is nonzero.

\subsection{Scope of the finite checks}

The accompanying \texttt{verify.py} compares the parabolic lists
at $2,3,5$. The direct Hermite and full $Z^2$ comparisons stop at
$3$. For both starting tensors the first positive denominator level
at $3$ is exhaustive. Higher levels and the first level at $5$ are
sampled. These finite computations do not establish universal counts,
analytic estimates, disintegration, tightness, entropy or convergence.

\section*{Author Contributions / AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}